\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,margin=1.02in]{geometry}
\usepackage[nomath]{lmodern}
\usepackage{amsmath,amssymb,booktabs,pict2e,xcolor,hyperref}
\definecolor{ink}{RGB}{22,65,102}
\definecolor{accent}{RGB}{186,75,30}
\hypersetup{pdftitle={The St. Petersburg Paradox, Collateral, and the Limits of Rational Valuation Under Extreme Uncertainty},
pdfauthor={C. M. Hong},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\ifdefined\pdfgentounicode
\input glyphtounicode
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{benchmark}[theorem]{Benchmark}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{scaling}{Lemma (Binary rescaling)}
\newcommand{\E}{\mathbb E}

\title[St. Petersburg, collateral and extreme uncertainty]{The St. Petersburg Paradox, Collateral, and the\\ Limits of Rational Valuation Under\\ Extreme Uncertainty}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\begin{document}
\begin{abstract}
We distinguish individual valuation, arbitrage-free prices and the cost of guaranteeing a St.~Petersburg prize. For gains and losses in aggregate consumption we study when marginal values are finite. For a wager the seller must finance delivery. Under strict gains from trade and beliefs uniformly comparable to the fair-coin law, equilibrium is unique for sufficiently large collateral per ticket. The seller commits asymptotically all initial wealth if and only if the gap between the parties' expected deliveries diverges. Nonincreasing absolute risk aversion of both agents ensures uniqueness at every cap with strict gains from trade. For one pair outside this class, at least three prices coexist at some cap whenever less than all sale proceeds can be pledged. Full pledgeability restores uniqueness for this pair.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:setup}

The St.~Petersburg paradox, posed in correspondence by Nicolaus I Bernoulli in 1713, reformulated in terms of coin tosses by Gabriel Cramer in 1728 \cite[letters 1 and 8]{Letters}, and published by Daniel Bernoulli in 1738 \cite{Bernoulli1738}, asks for the rational value of a contingent claim paying $2^{n-1}$ dollars if the first head in a sequence of fair coin tosses occurs on toss $n$. Each state $n$ contributes $2^{-n}2^{n-1}=1/2$ to the expected payoff, so the physical expectation diverges.
\begin{equation}\label{eq:physical}
 \E_P[X]=\sum_{n=1}^{\infty}2^{-n}2^{n-1}
         =\sum_{n=1}^{\infty}\frac12=\infty .
\end{equation}

Expected monetary value alone would justify paying any finite price. Yet a buyer paying \$20 loses money if the first head occurs within five tosses, an event of probability $31/32$. Cramer used the same price, in the monetary units of his day, to illustrate the disparity between mathematical expectation and ordinary judgment \cite[letter~8]{Letters}.

Historical resolutions fall into three families. \emph{Probability truncation} disregards events of sufficiently small probability. \emph{Payoff truncation} limits the prize to the resources available for payment. \emph{Diminishing marginal utility} replaces the expected monetary payoff by the expected utility of the resulting wealth. These approaches give different answers in part because they address different questions.

We distinguish five valuation concepts often conflated in discussions of the paradox. These are physical expectation, individual reservation price, complete-market equilibrium price, incomplete-market no-arbitrage bounds and superhedging cost.

The prize may create wealth or transfer it. If it adds to output, what is one more dollar worth in states of extraordinary abundance? If it is a wager, who can deliver the prize, and at what price will the parties trade? Section~\ref{sec:weitzman} returns to the first question when aggregate consumption approaches zero.

With cash as the only other asset, \$20 is an arbitrage-free price, yet no finite cash reserve guarantees even a fraction of the uncapped prize. How much will the seller pledge as the probability of a shortfall tends to zero? Theorem~\ref{th:sat} on page~\pageref{th:sat} relates the answer to disagreement over expected delivery.

\newpage
\subsection{Main contributions and relation to the literature}
The principal results concern the price and quantity of a claim whose payment is limited by the collateral pledged for its delivery. Let $C$ denote collateral per ticket, $t$ the number of tickets sold, $W_s$ the seller's initial wealth and $\mu_i=\E_i[\min(X,C)]$ the expected delivery under agent $i$'s beliefs. Under the hypotheses of Theorem~\ref{th:sat}, equilibrium is eventually unique, the price satisfies $p=\mu_b+O(1)=\Theta(\log C)$, and
\[
 Ct\longrightarrow W_s
 \quad\Longleftrightarrow\quad
 \mu_b-\mu_s\longrightarrow\infty .
\]
Thus the seller may commit nearly all available wealth even as the probability of a shortfall tends to zero. The argument proceeds in five steps.

\begin{enumerate}
\item \textbf{No-arbitrage pricing and delivery.} Following Harrison and Kreps \cite{Harrison1979}, Aase \cite{Aase2001} and Swart \cite{Swart2016}, we examine the restrictions imposed by trading. The two benchmarks below give the limits of the historical rules as market quotations and the exact interval of admissible prices when only finitely many state prices are observed.
\item \textbf{Complete-market equilibrium.} When a prize adds to aggregate resources, finite expected utility bounds its marginal valuation by concavity. Theorem~\ref{thm:existence} gives the integrability conditions for a supporting equilibrium.
\item \textbf{Menger's problem.} Lemma~\ref{lem:uniform_gains} shows that marginal valuation is finite for every nonnegative addition to aggregate consumption precisely when $wu'(w)$ is bounded at high wealth. The criterion distinguishes preferences whose relative risk aversion approaches one from below.
\item \textbf{Collateral equilibrium.} Sections~\ref{sec:fund}--\ref{sec:funding} study how the resources backing a promise affect trade \cite{Geanakoplos2010,Simsek}. Proposition~\ref{prop:ara} extends the uniqueness argument of He and Treich \cite{HTdraft} to the funding constraint. Proposition~\ref{prop:limit} determines how quickly the seller's unpledged wealth vanishes for a particular family of beliefs. For two agents outside the scope of Proposition~\ref{prop:ara}, Theorem~\ref{th:count} establishes exactly three prices on an interval of caps. Theorem~\ref{th:pledge} shows that some cap admits at least three prices whenever less than all sale proceeds can be pledged. For this pair full pledgeability restores uniqueness at every cap.
\item \textbf{Two-sided consumption risk.} Returning to aggregate consumption, we relate the upper-tail criterion to the lower-tail restrictions studied by Weitzman \cite{Weitzman2009} and Ikefuji et al.\ \cite{Ikefuji2015}. Theorem~\ref{thm:twosided} brings together the conditions for finite marginal values and for equilibrium with finite expected utility.
\end{enumerate}
\subsection{Historical approaches to the paradox}
\emph{Probability truncation.} Jacob Bernoulli's distinction between moral and absolute certainty \cite[Part IV]{Bernoulli1713} underlies the first approach. In his reply to Cramer, Nicolaus observed that the probability of recovering the stake of \$20 is only $1/32$. Disregarding each outcome of probability at most $1/32$ leaves four terms and a value of \$2. Retaining the outcome of probability exactly $1/32$ gives \$2.50, an alternative he discussed with Daniel Bernoulli in 1732 \cite[letters 9 and 18]{Letters}.

Buffon's general threshold was one in ten thousand. For the St.~Petersburg game he relaxed it to approximately one in a thousand and retained the tenth term, of probability $1/1024$, obtaining five \'ecus \cite[secs.~VIII and XX]{Buffon1777}. In his experiment, 2,048 games yielded 10,057 \'ecus, an average of 4.91 \cite[sec.~XVIII]{Buffon1777}. A single game ending on toss 15 would have paid more than the entire sum. Excluding an infinite run of tails, a concern raised by d'Alembert \cite{Alembert}, leaves \eqref{eq:physical} unchanged. The divergence is due entirely to finite runs.
\newpage
\emph{Payoff truncation.} Cramer considered a ceiling of $2^{24}$ monetary units \cite[letter 8]{Letters}. Expressed in dollars, his calculation gives
\[
 \E_P\min(X,2^{24})=\frac{24}{2}+2^{24}P(\tau>24)=12+1=13,
\]
where $\tau$ denotes the first toss yielding heads. The last dollar distinguishes capping the payment from discarding the remaining outcomes. Fontaine \cite{Fontaine1764} counted both players' stakes among the resources available for payment. Buffon \cite[sec.~XVII]{Buffon1777} and Poisson \cite[p.~73]{Poisson1837} likewise considered the resources of the party promising the prize.

\emph{Diminishing marginal utility.} Cramer's square-root valuation gives $(\E_P\sqrt X)^2\simeq2.91$. Daniel Bernoulli \cite[secs.~17--19]{Bernoulli1738} distinguished the value of a ticket already owned from the price at which a player would acquire it. With logarithmic utility and initial wealth $W$, the latter price $b(X)$ satisfies
\[
 \sum_{n\ge1}2^{-n}\log(W-b(X)+2^{n-1})=\log W,\qquad W-b(X)+1>0.
\]
The series converges because the logarithm grows only linearly in $n$. Consider, for example, a buyer whose entire wealth is \$20. Paying \$20 for the ticket leaves the buyer with $X$ at settlement. Since
\[
 \E_P[\log X]=\log 2\sum_{n\ge1}(n-1)2^{-n}=\log 2<\log 20,
\]
the buyer declines the wager. The \$2 certainty equivalent describes the buyer's final wealth after paying the full \$20. At a lower price the buyer retains the unspent balance as well as the prize. Solving the indifference equation above with $W=20$ gives a reservation price of approximately \$3.31.

The convergence argument depends on the relation between the growth of the prizes and that of utility. As Menger \cite{Menger1934}, Arrow \cite{Arrow1974} and Samuelson \cite{Samuelson1977} explain, any utility unbounded above admits a super St.~Petersburg game with infinite expected utility. For example, prizes $\exp(2^n)$ suffice for logarithmic utility.
\subsection{Mathematical setup and valuation taxonomy}
Let $(\Omega,\mathcal F,P)$ be the probability space with $\Omega=\mathbb N=\{1,2,\ldots\}$, $\mathcal F=2^{\mathbb N}$ and $P(\{n\})=p_n=2^{-n}$. The ideal claim is $X(n)=2^{n-1}$. Write $\mathcal L_+$ for the cone of finite nonnegative contingent claims and $\ell^\infty_+$ for its bounded subcone. The distinction between the two forms of truncation is expressed by
\[
 X_T=X\mathbf1_{\{\tau\le T\}},\qquad Y_C=\min(X,C).
\]
Both $X_T$ and $Y_{2^T}$ converge pointwise to $X$, yet $\E_P X_T=T/2$ and $\E_P Y_{2^T}=T/2+1$ for every $T$. The difference persists however far the truncation is postponed.

\begin{center}
\small\textsc{Table 1.} Valuation concepts for the ideal St.~Petersburg claim\par\smallskip
\renewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}lll@{}}\toprule
Valuation concept & Formal expression & Value for $X$\\\midrule
Physical expectation & $\sum_{n\ge1}p_n X(n)$ & $+\infty$\\
Reservation price & $\E_P u(W-b(X)+X)=u(W)$ & Finite for log utility\\
Complete-market value & $\E_P[M_W X]$ & Depends on $M_W$\\
No-arbitrage prices & $\{\E_Q X:Q\in\mathcal Q_K,\ \E_Q X<\infty\}$ & $(L_K,\infty)$\\
Superhedging cost & $\inf\{\pi(Z)\mid Z\in\mathcal M_K,\ Z\ge X\}$ & $+\infty$\\\bottomrule
\end{tabular}
\end{center}
Here $M_W$ denotes the state-price density. The last two rows refer to the incomplete market with cash and the first $K$ state claims, specified below.
\newpage
\subsection{Axiomatic classification of historical solutions}
Let $\mathcal X\subseteq\mathcal L_+$ be a convex cone containing $\ell^\infty_+$ and $X$. Suppose that cash earns no interest and that claims may be bought and sold at a common price, with unrestricted borrowing and lending. A zero-cost portfolio whose payoff is nonnegative in every state and strictly positive with positive probability constitutes an arbitrage. For finite quotations, a pricing functional $\pi$ on $\mathcal X$ must satisfy the following conditions.
\begin{itemize}
\item[(A1)] \emph{Strict monotonicity.} If $Y\ge Z$ and $P(Y>Z)>0$, then $\pi(Y)>\pi(Z)$.
\item[(A2)] \emph{Subadditivity.} $\pi(Y+Z)\le\pi(Y)+\pi(Z)$.
\item[(A3)] \emph{Normalization.} $\pi(0)=0$ and $\pi(1)=1$.
\end{itemize}
If the inferior claim costs at least as much, sell it and buy the superior claim. Trading the package against its parts forces equality in (A2).
\begin{benchmark}[Historical solutions as market-pricing rules]\label{prop:tests}
The following prescriptions cannot serve as a common list of trading prices.
\begin{enumerate}
\item Assign price zero to every event claim with probability below a fixed $\epsilon\in(0,1/2)$.
\item Give $X$ the same finite price as $X_T$ or $Y_C$ for finite $T$ or $C$.
\item Quote each claim at the same buyer's separate reservation price, computed from fixed wealth $W>0$ and strictly increasing, strictly concave utility on $(0,\infty)$.
\end{enumerate}
\end{benchmark}
\begin{proof}
Choose $m$ with $2^{-m}<\epsilon$. By (A1) and (A3), a claim paying \$1 on $\{\tau=m\}$ must have positive price. Aggregation matters too. At Buffon's general threshold, the probabilities of tosses 14, 15 and 16 are each below $1/10{,}000$, yet add to $7/65{,}536>1/10{,}000$. By (A2) their union would still be free. On a space admitting a finite partition into such small events the rule would give away a certain \$1.

For the second rule, buy $X$ and sell the limited promise at the same price. The gain is $X\mathbf1_{\{\tau>T\}}$ or $(X-C)^+$, respectively. Both violate (A1).

For the third, take $0<c<W$. Let $Y$ pay $c$ on a first-toss head and $Z$ pay $c$ on a first-toss tail. At price $c/2$ each purchase alone preserves mean wealth and lowers expected utility by strict concavity. Continuity and strict monotonicity give $0<b(Y),b(Z)<c/2$. Thus $b(Y+Z)=c>b(Y)+b(Z)$, violating (A2).
\end{proof}
For a numerical illustration, take $W=2$, $c=1$ and logarithmic utility. Each separate reservation price $b$ solves $(2-b)(3-b)=4$, giving $b=(5-\sqrt{17})/2\simeq0.4384$. If those were selling prices, a trader could borrow $2b$, buy both claims and keep $1-2b\simeq0.1231$ whatever the first toss.

These trades require actual quotes. The buyer remains free to decline a sale at a personal buying price. Likewise, the second trade requires someone prepared to deliver the uncapped prize.
\newpage
\subsection{Incomplete-market bounds, superhedging and duality}
With only cash and the uncapped claim, every zero-cost portfolio at a price of \$20 has payoff proportional to $X-20$. Its sign varies with the outcome for every nonzero position. The same argument applies to any finite price above \$1. We now allow the prices of individual states to be observed.
Let $\mathcal M_K$ be the span of cash and $A_n=\mathbf1_{\{\tau=n\}}$ for $1\le n\le K$. Write $q_n>0$ for their prices and $q_*=1-\sum_{n=1}^K q_n>0$ for the price of \$1 on $\{\tau>K\}$. Let $\mathcal Q_K$ consist of the probability measures $Q\sim P$ with $Q(n)=q_n$ for $n\le K$.
\begin{benchmark}[Price bounds and the cost of a guarantee]\label{prop:bounds}
The finite arbitrage-free prices of $X$ when added to $\mathcal M_K$ form exactly
\[
 (L_K,\infty),\qquad L_K=\sum_{n=1}^K q_n2^{n-1}+q_*2^K.
\]
The static superhedging cost $\inf\{\pi(Z):Z\in\mathcal M_K,\ Z\ge X\}$ is infinite.
\end{benchmark}
\begin{proof}
Match the first $K$ prizes exactly and buy a payment of $2^K$ dollars on the remaining event. The result is $Y_{2^K}$, with cost $L_K$. It pays the minimum prize on the tail, so $X$ dominates it strictly on $\{\tau>K+1\}$. This excludes the lower endpoint.

Conversely, keep $Q(n)=q_n$ for $n\le K$ and distribute the remaining mass as
\[
 Q(K+j)=q_*(1-r)r^{j-1},\quad j\ge1,\qquad 0<r<1/2 .
\]
All states have positive weight. These weights price the existing assets correctly and give
\[
 \E_Q X=\sum_{n=1}^K q_n2^{n-1}+q_*2^K\frac{1-r}{1-2r}.
\]
As $r$ ranges over $(0,1/2)$ the value runs through $(L_K,\infty)$. At the corresponding quote every zero-cost portfolio has zero $Q$-mean, excluding arbitrage. Finally every portfolio in $\mathcal M_K$ is constant on the tail, so none can cover $X$ there.
\end{proof}

\emph{Finitely additive prices.} The proof uses countably additive prices. A positive continuous linear functional $\psi$ on bounded claims has a countably additive part $\psi_c$ and a purely finitely additive part $\psi_p$ \cite{Yosida1952}. The latter vanishes on finite sets. Since $X$ is unbounded, $\psi(X)$ is outside the stated domain. Instead compare two sequences of bounded claims, with $a_n=\psi_c(\{n\})$.
\[
 \psi(X_T)=\sum_{n\le T}a_n2^{n-1},\qquad
 \psi(Y_{2^T})=\psi(X_T)+2^T\left(\sum_{n>T}a_n+\psi_p(\Omega)\right).
\]
The first sequence sees only the individual state prices. If $\psi_p(\Omega)>0$, the second diverges even when the first stays bounded. In that case no finite positive linear extension can price $X$, since $X\ge Y_{2^T}$ for every $T$. Thus the two ways of truncating the game can have very different pricing implications.

The impossibility of superhedging is independent of the choice of state prices. Every portfolio in $\mathcal M_K$ has a bounded payoff. To determine whether the unbounded claim can be honoured, we must specify the resources available at settlement.
\newpage
\section{When the prize adds to consumption}\label{sec:equilibrium}
Consider two tickets with the same prizes and probabilities. One represents the output of an invention. The other is a wager paid by a neighbour. If the invention makes everyone richer in the states with enormous prizes, an extra dollar there may have very little value. A transfer between neighbours leaves aggregate resources unchanged. We first isolate the effect of aggregate resources on state prices. For related consumption-based valuation problems see Martin \cite{Martin2012,Martin2013}.

\subsection{A complete-market benchmark}
On a probability space $(\Omega,\mathcal F,P)$, a representative consumer has initial endowment $W_0>0$ and terminal endowment $0<W<\infty$ almost surely. Let $u$ be strictly increasing, strictly concave and continuously differentiable on $(0,\infty)$ and $\beta>0$. Prices are in date-zero consumption units. A finite countably additive measure $Q$ equivalent to $P$ prices claims in $L^1(Q)$ by $\pi(f)=\int f\,dQ$. For a nonnegative payoff outside this space we use the extended integral. The bond price $\pi(1)$ is now determined in equilibrium.

The consumer chooses $c_0>0$ and positive $c_1\in L^1(Q)$ to maximize
\[
 U(c_0,c_1)=u(c_0)+\beta\E_P u(c_1)
 \quad\text{subject to}\quad c_0+\pi(c_1)\le W_0+\pi(W).
\]
Market clearing requires the consumer to hold the endowment. The question is whether state prices can support this allocation with finite utility and finite wealth.

\begin{theorem}[Supporting prices]\label{thm:existence}
Such an equilibrium with finite $Q$, $W\in L^1(Q)$ and finite utility exists if and only if
\begin{equation}\label{eq:exist}
 \E_P |u(W)|<\infty,\qquad \E_P u'(W)<\infty.
\end{equation}
Its unique state-price density is $M_W=\beta u'(W)/u'(W_0)$.
\end{theorem}
\begin{proof}
Finite utility requires the first condition. To identify any supporting $Q$, set $B_j=\{1/j\le W\le j\}$. If $h$ is bounded and supported on $B_j$, both signs of
\[
 (c_0,c_1)=(W_0-\epsilon\pi(h),\,W+\epsilon h)
\]
are feasible for sufficiently small $|\epsilon|$. On $B_j$ consumption stays within a compact subinterval of $(0,\infty)$, so differentiation under the integral gives $u'(W_0)\pi(h)=\beta\E_P[u'(W)h]$. Set $h=\mathbf1_{A\cap B_j}$ and let $j\to\infty$. Monotone convergence gives $Q(A)=\int_A M_W\,dP$ for every measurable $A$. Finiteness of $Q$ gives the second condition. Restricting the perturbations to $B_j$ allows consumption to approach zero.

Conversely, under \eqref{eq:exist}, set $dQ=M_W\,dP$. This measure is finite and equivalent to $P$. Concavity gives $0\le wu'(w)\le u(w)-u(W_0)+W_0u'(w)$, so $W\in L^1(Q)$. For an affordable plan the tangent at $W$ bounds the positive part of $u(c_1)$ by an integrable function. Expected utility is therefore defined, possibly equal to $-\infty$. Applying the tangent inequality at both dates gives
\[
 U(c_0,c_1)-U(W_0,W)\le
 u'(W_0)\big[c_0+\pi(c_1)-W_0-\pi(W)\big]\le0 .
\]
Thus holding the endowment is optimal.
\end{proof}

\newpage
\subsection{The same prize in different economies}
Write $\pi_W(Y)=\E_P[M_WY]$ for the marginal valuation of a nonnegative claim $Y$. The expression makes sense as an extended integral even if \eqref{eq:exist} fails. We reserve the term \emph{equilibrium price} for cases in which the supporting equilibrium exists and the claim has finite value.

\begin{corollary}[The St.~Petersburg prize]\label{cor:sys}
For $P(n)=2^{-n}$ and $X(n)=2^{n-1}$ the following hold.
\begin{enumerate}
\item If aggregate consumption is bounded above, then $\pi_W(X)=\infty$.
\item If $W=W_0+\alpha X$ for some $\alpha>0$, then
\[
 \pi_W(X)<\infty\quad\Longleftrightarrow\quad
 \int_{W_0+\alpha}^\infty \frac{u'(x)}{x}\,dx<\infty .
\]
\end{enumerate}
\end{corollary}
\begin{proof}
Each state contributes $\beta u'(W(n))/(2u'(W_0))$. If $W(n)\le B$, these terms have a positive lower bound. In the second case apply the integral test to $u'(W_0+\alpha 2^{t-1})$. Substitution gives
\[
 \int_1^\infty u'(W_0+\alpha 2^{t-1})\,dt
 =\frac1{\log 2}\int_{W_0+\alpha}^\infty\frac{u'(x)}{x-W_0}\,dx .
\]
The denominators $x-W_0$ and $x$ are asymptotically equivalent.
\end{proof}

The first case includes a purely idiosyncratic transfer in an economy with constant aggregate consumption. The second treats the prize as a contribution to total output. In this case the physical probabilities and the sizes of the prizes still cancel. What remains is the decline in the marginal utility of a dollar. For constant relative risk aversion, $u'(w)=w^{-\gamma}$, the integral converges for every $\gamma>0$.

\subsection{Utility and marginal value can part company}
For an arbitrary finite nonnegative $Y$ let $W=W_0+\alpha Y$, with $\alpha>0$. The tangent at the final endowment gives
\[
 0\le\alpha Yu'(W)\le u(W)-u(W_0).
\]
Consequently
\begin{equation}\label{eq:gain}
 \pi_W(Y)\le\frac{\beta}{\alpha u'(W_0)}
 \big[\E_P u(W_0+\alpha Y)-u(W_0)\big].
\end{equation}
Finite expected utility is sufficient for a finite marginal valuation here. It also gives an equilibrium by Theorem~\ref{thm:existence}, since $W\ge W_0$ bounds marginal utility from above.

The converse fails even for logarithmic utility. Take $W_0=\alpha=1$ and $Y(n)=\exp(2^n)-1$. Each toss contributes one to expected log consumption, whereas
\[
 \E_P\log(1+Y)=\infty,\qquad
 \pi_W(Y)=\beta\E_P\frac{Y}{1+Y}\le\beta.
\]
The marginal valuation remains finite even though the agent assigns infinite expected utility to the endowment. The distinction will recur when we allow both gains and losses.

\newpage
\section{Menger's question for marginal valuation}\label{sec:upper}
Menger's construction chooses prizes sufficiently large to make expected utility infinite when utility is unbounded above \cite{Menger1934,Samuelson1977}. The last example suggests a different question. Can any choice of prize sequence also make its marginal valuation infinite? The distinction matters because a change in the prize here changes the resources available in the same state.

Fix $W_0,\alpha,\beta>0$. Let $\mathcal L_+$ denote nonnegative measurable payoffs finite almost surely. Assume that $u$ satisfies the conditions of Section~\ref{sec:equilibrium} and is twice continuously differentiable. Write $R(w)=-wu''(w)/u'(w)$ for relative risk aversion.

\begin{lemma}[A uniform criterion for gains]\label{lem:uniform_gains}
Suppose the space admits infinitely many disjoint events $A_n$ of positive probability. Then $\pi_{W_0+\alpha Y}(Y)$ is finite for every $Y\in\mathcal L_+$ if and only if
\begin{equation}\label{eq:upper}
 K_+=\sup_{w\ge W_0}wu'(w)<\infty .
\end{equation}
In that case all the valuations are at most $\beta K_+/(\alpha u'(W_0))$. Equivalently, the integrals $\int_{W_0}^w(1-R(x))\,dx/x$ are bounded above as $w$ varies over $[W_0,\infty)$.
\end{lemma}
\begin{proof}
For $W=W_0+\alpha Y$, we have $Yu'(W)\le Wu'(W)/\alpha$. Conversely, if $K_+=\infty$, continuity on compact intervals lets us choose $w_n\ge2W_0$ with $w_nu'(w_n)\ge2/P(A_n)$. Put $Y=(w_n-W_0)/\alpha$ on $A_n$, and zero elsewhere. The events are disjoint, so $Y$ is finite. Each $A_n$ contributes at least $1/\alpha$ to $\E_P[Yu'(W)]$. Finally, logarithmic differentiation gives
\begin{equation}\label{eq:rra}
 \log\frac{wu'(w)}{W_0u'(W_0)}=\int_{W_0}^w\frac{1-R(x)}{x}\,dx .
\end{equation}
Taking the supremum proves the last equivalence.
\end{proof}

\begin{corollary}[Relative risk aversion near one]\label{cor:rra_bounds}
If $R\ge1$ above $W_0$, all valuations are at most $\beta W_0/\alpha$. If $R\le1-\delta$ eventually for some $\delta>0$, a continuum of payoffs have infinite marginal value. When $R$ tends to one from below, either outcome is possible regarding finiteness.
\end{corollary}
\begin{proof}
In the first case the integral in \eqref{eq:rra} is nonpositive. In the second it diverges to $+\infty$. Varying the constructed payoff on $A_1$ leaves the divergent sum on the other events unchanged. For the last assertion take $u(w)=\log(w+c)$, $c>0$. Then $R=w/(w+c)$ and $wu'(w)<1$. By contrast, take $u'(w)=\log(w)/w$ for $w\ge e$, with $u'(w)=1/e+(e-w)^2$ below $e$. The derivative joins continuously with matching first derivatives and decreases strictly. Above $e$, $R=1-1/\log w$ and $wu'(w)=\log w$ is unbounded.
\end{proof}
These tests concern a family of endowments. Even if every possible output shock has a finite marginal value, no cash has yet been set aside to pay the winner of a wager.
\subsection*{Aggregate resources and settlement}
Suppose the first 24 state claims are priced at their fair-coin probabilities. Then $q_*=2^{-24}$ and $L_{24}=13$. Cramer's capped ticket is exactly the portfolio in the proof of Benchmark~\ref{prop:bounds}. The capped claim costs \$13 to replicate. A price of \$20 for the uncapped claim is consistent with no arbitrage. Neither number tells us whether a particular seller can honour the promise.

A productive investment may increase aggregate consumption in precisely those states in which it pays most. In a wager the payment must come out of the seller's resources. Comparing the valuations also requires a common numeraire.

In the output example with $W_0=\alpha=\beta=1$, the ticket's marginal valuation is $\E_P[X/(1+X)]<1$. The bond in that economy costs $\E_P[1/(1+X)]<1$ too. In fact the ticket costs strictly more than the bond, since $X\ge1$ with strict inequality on a set of positive probability. Expressing both prices in bond units restores the lower bound of Benchmark~\ref{prop:bounds} for $K=0$.
\newpage
\section{From valuation to collateral}\label{sec:fund}
\emph{A wager transfers existing wealth.} Return to cash as numeraire, with zero interest. The seller has $W_s$ dollars, no outside insurance and no other income. At a finite price $p$ the seller of $t>0$ uncapped tickets would have
\[
 W_s+tp-tX
\]
at settlement, even if the entire sale proceeds were available. Choose a toss $n$ with $2^{n-1}>p+W_s/t$. In that state the seller is insolvent, and the state has positive probability. Making the position arbitrarily small only postpones the first such toss. If the seller must remain solvent in every state, the only feasible quantity is zero.

\emph{A funded contract.} Suppose instead that each ticket is backed by $C>1$ dollars, with no recourse beyond the collateral. The buyer receives $Y_C$ and bears the shortfall $(X-C)^+$. If the seller can pledge a share $\lambda$ of the proceeds, each ticket requires $C-\lambda p$ dollars of initial wealth. For $1<p<C$ the funding constraint is
\[
 Ct\le W_s+\lambda pt
 \quad\Longleftrightarrow\quad t\le W_s/(C-\lambda p).
\]
Both parties must remain solvent. As in Fontaine's example, the timing of payment matters. At \$13 per ticket, Cramer's cap requires \$16,777,216 in advance if proceeds cannot be pledged. With full pledgeability, strict solvency requires initial wealth above \$16,777,203.
\subsection*{The cost of increasing coverage}
For $C=2^k$, the first $k$ outcomes contribute $k/2$ to the mean. The remaining outcomes contribute one further dollar, while only $\tau>k+1$ gives a strict shortfall. Write $m_C=\E_P Y_C$.
\begin{center}
\small
\textsc{Table 2.} Fair-coin delivery and cash coverage\par\smallskip
\begin{tabular}{@{}rrrrr@{}}\toprule
$k$ & Cap $C$ & Mean $m_C$ & $P(X>C)$ & $C/m_C$\\\midrule
0&1&1&$1/2$&1.00\\
4&16&3&$1/32$&5.33\\
10&1,024&6&$1/2{,}048$&170.67\\
20&1,048,576&11&$1/2{,}097{,}152$&95,325.09\\
24&16,777,216&13&$1/33{,}554{,}432$&1,290,555.08\\
30&1,073,741,824&16&$1/2{,}147{,}483{,}648$&67,108,864.00\\\bottomrule
\end{tabular}
\end{center}
These are fair-coin means. With identical beliefs and strictly concave preferences, the mean supports zero trade for a risky ticket. The first row is riskless. In the trading model the two agents disagree and both price and quantity are determined by their choices.

\emph{Relation to earlier markets.} He and Treich \cite[Example~1]{HTdraft} obtain three prices with quadratic utility. Their Proposition~1 gives uniqueness under nonincreasing absolute risk aversion. Toda and Walsh \cite{Toda} obtain multiplicity with constant relative risk aversion in exchange economies. See also \cite{HeTreich2017,GW}. As in the collateral literature \cite{Geanakoplos2010,Simsek}, the resources behind a promise affect trade. Here the same cap governs the prize and the number of tickets the seller can fund. Figure~\ref{fig:folds} shows how the same two agents can agree on three different prices at a single cap.

\emph{The equilibrium question.} With cash and $Y_C$ alone, every $p\in(1,C)$ passes the no-arbitrage test since $Y_C-p$ takes both signs. Even this narrower interval does not tell us whether any tickets change hands. At zero trade the buyer's marginal gain has the sign of $\E_bY_C-p$ and the seller's has the sign of $p-\E_sY_C$. With identical beliefs, strict concavity leaves no price at which both want a positive trade. This is why we allow disagreement about the expected delivery.

Raising $C$ improves delivery per ticket but limits supply. Section~\ref{sec:condition} treats equilibrium for claims of finite support. Theorem~\ref{th:sat} determines when the seller commits nearly all initial wealth to the St.~Petersburg claim.
\newpage
\section{A sufficient condition for uniqueness}\label{sec:condition}
Consider first any nonconstant payoff $Y$ with finite support, minimum $1$ and maximum $C>1$. Agents $i=b,s$ assign positive probability to every outcome. Write $\mu_i=\E_iY$ and assume $\mu_s<\mu_b$. With cash as numeraire, wealths $W_i>0$ and quantity $t\ge0$, agent $i$ maximizes
\[
 \E_i u_i(w_i),\qquad w_i=W_i+t z_i,\qquad z_b=Y-p,\quad z_s=p-Y .
\]
Both utilities on $(0,\infty)$ are strictly increasing, strictly concave and $C^2$, with $u_i'(0+)=\infty$. Each agent requires positive wealth in every state. The seller alone faces the funding constraint
\[
 Ct\le W_s+\lambda pt,\qquad 0\le\lambda\le1.
\]
The fraction $\lambda$ of sale proceeds can finance collateral. At $\lambda=0$ the seller must fund it in advance. Equilibrium requires a common optimal $t>0$. Thus $W_b>t(p-1)$ and, for $1<p<C$, $t\le T(p)=W_s/(C-\lambda p)$, strictly at $\lambda=1$. Set
\[
 H_i(v)=u_i'(W_i+v)+v u_i''(W_i+v),\qquad B_i(d)=\min_{0\le v\le d}H_i(v).
\]
\begin{theorem}\label{th:unique}
A positive-trade equilibrium exists and satisfies $\mu_s<p<\mu_b$. It is unique for each funding rule if
\begin{equation}\label{eq:test}
 \E_b B_b\left(W_s\frac{Y-1}{C-1}\right)>0,\qquad
 B_s\left(W_s\frac{\mu_b-1}{C-\mu_b}\right)>0.
\end{equation}
Let $L_b=\max_{[W_b/2,W_b+2W_s]}|u_b''|$. If $R:=2W_s\mu_b/C<\min(W_b/2,W_s)$, then
\begin{equation}\label{eq:error}
 0<\mu_b-p\le\frac{2W_sL_b}{C u_b'(W_b)}\,\E_b[(Y-p)^2].
\end{equation}
\end{theorem}
\begin{proof}
The derivative $D_i=\E_i[u_i'(w_i)z_i]$ decreases strictly in $t$. At zero its sign is that of $\mu_b-p$ or $p-\mu_s$ respectively, giving the price restriction. On $[\mu_s,\mu_b]$ demand is zero at $\mu_b$ and otherwise solves $D_b=0$, since $D_b\to-\infty$ at insolvency. Supply is zero at $\mu_s$. Above $\mu_s$ it equals $T(p)$ if $\lambda<1$ and $D_s(T(p),p)\ge0$, and otherwise solves $D_s=0$. At $\lambda=1$, $D_s\to-\infty$ at the cap. Both choices are continuous by bracketing interior zeros with strict signs. At a boundary optimum one nearby interior test suffices since $C-\lambda p\ge C-\mu_b>0$. Excess demand changes sign, giving existence.

Since $\lambda\le1$, $t\le T(p)\le W_s/(C-p)$, with the second inequality strict if $\lambda<1$. Thus
\[
 t(z_b)_+\le W_s\frac{Y-1}{C-1},\qquad
 t(z_s)_+\le W_s\frac{\mu_b-1}{C-\mu_b}.
\]
Here $(Y-p)/(C-p)$ is nonincreasing in $p$. The derivatives $-\partial_pD_b$ and $\partial_pD_s$ average $u_i'(w_i)+tz_i u_i''(w_i)$, at least $u_i'(W_i)$ for $z_i\le0$ and equal to $H_i(tz_i)$ otherwise. Thus \eqref{eq:test} makes both derivatives positive. Supply is nondecreasing since the cap also relaxes. If $p_1<p_2$ cleared with $t_1\le t_2$, then $t_1$ is feasible throughout and $0=D_b(t_2,p_2)\le D_b(t_1,p_2)<D_b(t_1,p_1)=0$.

The separate bound on $R$ gives $\mu_b<C/2$, $t\le2W_s/C$, $tp\le R$ and $W_b/2\le w_b\le W_b+2W_s$. Subtract $D_b(t,p)=0$ from $D_b(0,p)$ and use $|u_b'(W_b)-u_b'(w_b)|\le L_b t|z_b|$ to get \eqref{eq:error}.
\end{proof}
\begin{proposition}\label{prop:ara}
If both agents have nonincreasing absolute risk aversion $A_i=-u_i''/u_i'$, the equilibrium is unique for every $C$ with strict gains and every funding rule. This includes constant relative risk aversion.
\end{proposition}
\begin{proof}
Adapt He and Treich \cite[Prop.~1]{HTdraft}. At any zero of $D_i$ for fixed $t$, the sign relation $(A_i(w_i)-A_i(W_i))z_i\le0$ gives
\[
 \E_i[u_i'(w_i)(1-tz_i A_i(w_i))]\ge\E_i[u_i'(w_i)]-t A_i(W_i)D_i>0.
\]
Thus $D_s$ crosses zero only upwards in price and $D_b$ only downwards. The cap relaxes, so a previously supplied quantity remains feasible with nonnegative seller derivative. Supply cannot fall. At two clearing prices $p_1<p_2$ this would give $D_b(t_1,p_2)\ge0$ after a downward crossing at $p_1$, a contradiction.
\end{proof}
\newpage
\section{When does the seller commit all available wealth?}
We now apply Theorem~\ref{th:unique} to the St.~Petersburg ticket. As the cap rises, each ticket requires more collateral and the seller can issue fewer of them. Which effect determines the total amount pledged? We first show why a sufficiently large cap gives a unique price even without the risk aversion restriction of Proposition~\ref{prop:ara}.

\subsection*{A simpler sufficient test}
With $L^+=\max_{[W_b,W_b+W_s]}|u_b''|$, the buyer side of \eqref{eq:test} is at least
\[
 P_b(Y=1)u_b'(W_b)-L^+W_s(\mu_b-1)/(C-1).
\]
Indeed $H_b(v)\ge-L^+v$. Using all low outcomes in \eqref{eq:test} can substantially improve this estimate.

Let $P(n)=2^{-n}$ for $n\ge1$ and $X(n)=2^{n-1}$. A non-recourse ticket delivers $Y=\min(X,C)$, so the buyer bears the shortfall on $\{X>C\}$. For $N=\lfloor\log_2 C\rfloor+1$, direct summation gives
\begin{align}
 \E_P Y&=N/2+C2^{-N},& \E_P Y^2&=(2^N-1)/2+C^2 2^{-N}\le2C,\label{eq:mom}\\
 \frac1{2C}&\le P(X>C)=2^{-N}<\frac1C. \nonumber
\end{align}
The lower probability bound includes equality at every dyadic cap.
\begin{theorem}\label{th:sat}
Fix wealths and utilities. As $C\to\infty$, allow beliefs and $\lambda$ to vary, with $\mu_s<\mu_b$ and $mP\le P_i\le MP$ for fixed $0<m\le M<\infty$. Eventually equilibrium is unique, $p=\Theta(\log C)$ and $0<\mu_b-p=O(1)$. Moreover,
\begin{equation}\label{eq:iff}
 Ct\longrightarrow W_s\quad\Longleftrightarrow\quad \mu_b-\mu_s\longrightarrow\infty .
\end{equation}
In this case $\mu_b-p=\Theta(1)$.
\end{theorem}
\begin{proof}
The bounds $m\E_P Y\le\mu_i\le M\E_P Y$ and \eqref{eq:mom} give $\mu_i=\Theta(\log C)$ and $\E_i Y^2=O(C)$ uniformly. Since $P_b(Y=1)\ge m/2$, the simpler buyer bound is eventually positive. The seller argument in \eqref{eq:test} tends to zero and $H_s(0)>0$. Thus uniqueness follows. Since $R=O((\log C)/C)$, \eqref{eq:error} gives the price assertions. Also $tp=o(1)$ and $Ct\le W_s+o(1)$.

If $Ct\le W_s-\epsilon$ along a subsequence, supply is interior and seller wealth stays in $[\epsilon,2W_s]$ eventually. The same mean value estimate used for the buyer gives $u_s'(W_s)(p-\mu_s)\le O_\epsilon(t)\E_s[(Y-p)^2]=O_\epsilon(1)$. Together with the price bound this rules out a diverging gap.

Conversely suppose $Ct\to W_s$. At the optimum $D_s(t,p)\ge0$, including at a binding cap. Each state contributes nonnegatively to $D_s(0,p)-D_s(t,p)$ by concavity. Keeping only $\{X>C\}$ gives
\[
 u_s'(W_s)(p-\mu_s)\ge
 P_s(X>C)(C-p)\big[u_s'(W_s-t(C-p))-u_s'(W_s)\big].
\]
The prefactor is bounded away from zero. The bracket diverges since $tp\to0$ and $u_s'(0+)=\infty$. This proves necessity. The corresponding buyer bound is
\[
 u_b'(W_b)(\mu_b-p)\ge
 P_b(X>C)(C-p)\big[u_b'(W_b)-u_b'(W_b+t(C-p))\big].
\]
Here the bracket tends to $u_b'(W_b)-u_b'(W_b+W_s)>0$.
\end{proof}
The net amount drawn from initial wealth is $(C-\lambda p)t=Ct+o(1)$. Thus the equivalence concerns the seller's own resources even under simultaneous settlement.

\subsection*{An explicit cutoff}
Choose $\delta>0$ with $B_s(\delta)>0$ and an integer $K\ge1$ such that, for $U=M(K+3)/2$,
\[
 U<2^K,\qquad \frac{W_s U}{2^K-U}<\delta,\qquad
 \frac{L^+W_s U}{2^K-1}<\frac m2 u_b'(W_b).
\]
These tests ensure uniqueness for all $C\ge2^K$ with strict gains. For $2^j\le C<2^{j+1}$ use $\mu_b\le M(j+3)/2$ in the simpler buyer bound and the seller test. The ratios decrease with $j\ge K$. For known beliefs one may use their actual mass at one. In the example of Section~\ref{sec:count}, \eqref{eq:test} itself gives $C\ge23/3$, hence $K=3$, and a separate argument gives $C\ge4$.
\newpage
\section{How much wealth remains unpledged?}\label{sec:phase}
Theorem~\ref{th:sat} tells us when the seller pledges nearly all initial wealth. How much remains available for other purposes? To isolate the effect of the cap, suppose the agents disagree only about the probability that the first toss is tails. Write $H=\{n\ge2\}$ and fix $1>a=P_b(H)>b=P_s(H)>0$. Conditional on $H$, both agents use $P(\cdot\mid H)$. The seller has logarithmic utility. Wealths, buyer utility and the funding rule are as in Section~\ref{sec:condition}.

Write $C=\rho_k B$, $B=2^k$, $1\le\rho_k<2$. The two capped means are $1+a(k+\rho_k-1)$ and $1+b(k+\rho_k-1)$. Their difference diverges, so $Ct\to W_s$.

\begin{proposition}\label{prop:limit}
Suppose $\rho_k\to\rho$ and $k(\rho_k-1)\to\eta\in[0,\infty]$. Set $d(y)=1-u_b'(W_b+W_s y)/u_b'(W_b)$. Then
\[
 \mu_b-p\to a\left[\rho d(1)+\sum_{j=0}^{\infty}d(2^{-j}/\rho)\right],
 \qquad k(W_s-Ct)\to s,
 \qquad \frac{a-b}{W_s}=\frac{b\rho}{s}+\frac b{s+W_s\eta/\rho}.
\]
The last equation determines $s>0$, with the last term zero for $\eta=\infty$.
\end{proposition}
\begin{proof}
By Theorem~\ref{th:sat}, $Ct\to W_s$ and $p=ak+O(1)$. Write $Z=Y-p$. The buyer condition gives $\mu_b-p=\E_b[Z(1-u_b'(W_b+tZ)/u_b'(W_b))]$. The event $X>B$ has probability $a/B$ and contributes $a\rho d(1)$ in the limit. For $X=B2^{-j}$, $0\le j<k$, the probability is $a/X$, giving limit $ad(2^{-j}/\rho)$ at fixed $j$. On $p<X\le B$ these terms are bounded by a constant times $tX=O(2^{-j})$. States with $X\le p$ contribute $O(tp^2)=o(1)$ by the same mean value bound. Dominated convergence proves the price limit.

Put $v=W_s-t(C-p)$ and $s_k=kv$. On $X<B$ seller wealth is eventually at least $W_s/3$ since $Y\le C/2$. Replacing its reciprocal by $1/W_s$ in $D_s$ on these states costs $O(t\E_s Z^2)=O(1)$. Both $X>B$ and $X=B$ have seller probability $b/B$. Their contributions to $\E_s Z$ are $O(1)$ since $C/B<2$. All errors are uniform even when $\rho_k\to1$, since $t=O(1/C)$ and $\E_s Z^2=O(C)$. Thus
\[
 0\le D_s/k=\frac{a-b}{W_s}+O(k^{-1})
 -\frac{b(\rho_k-p/B)}{s_k}-\frac{b(1-p/B)}{s_k+kt(C-B)} .
\]
This bounds $s_k$ away from zero. A binding constraint would give $s_k=k(1-\lambda)tp=o(1)$, so eventually $D_s=0$. This bounds $s_k$ above as well. Since $kt(C-B)\to W_s\eta/\rho$, every limit point solves the stated strictly monotone equation. Finally $ktp=o(1)$.
\end{proof}
At $C=2^k$ the limit of $k(W_s-Ct)$ is $2bW_s/(a-b)$. At $C=(1+k^{-1/2})2^k$ it is half as large, although the limiting price discount is identical. Only in the first case does $X=B$ exhaust the cap.

Take $a=4/5$, $W_b=W_s=2$ and $u_b'(w)=g(w)=1/[w(1+(2w/5)^{24})]$. The discount oscillates. At $\rho=1$ and $1.6$ the limits round to $3.124744$ and $3.077415$, respectively. The script sums $0\le j<40$ and bounds the remaining series by $25\cdot2^{-39}$, since $-wg'(w)/g(w)\le25$ gives $0\le d(y)\le25y$.
\subsection*{Why the two large outcomes matter}
A seller who has posted nearly all available wealth values a dollar especially highly in states that leave very little consumption. At the dyadic limit $C=B$, the events $X=B$ and $X>B$ have exactly the same effect on consumption. Moving $C$ above $B$ separates these events. Their difference in terminal wealth is $t(C-B)$, which can be comparable to, or much larger than, the remaining wealth $v$. The parameter $\eta$ compares these quantities on the scale relevant to the seller's first-order condition. The buyer stays away from zero wealth and the price discount has no corresponding discontinuity at $\rho=1$.

\subsection*{Can one contract have several prices?}
Doubling a sufficiently large cap roughly halves the quantity traded, and the equilibrium price is unique. At a smaller cap, could the same buyer and seller trade the same contract at several distinct equilibrium prices under a single funding rule? We keep the preceding family of beliefs and examine a pair of preferences for which the answer is yes.

\newpage
\section{A market with two changes in the number of prices}\label{sec:count}
Use the numerical example of Section~\ref{sec:phase} with $\lambda=0$, $W_b=W_s=2$ and
\[
 P_b(H)=4/5,\quad P_s(H)=1/1000,\quad
 u_s(w)=\log w,\quad u_b'(w)=g(w)=\frac1{w[1+(2w/5)^{24}]} .
\]
The density ratios lie in $[0.002,1.998]$, $\mu_b>\mu_s$ for every $C>1$, and $g$ decreases strictly from infinity. The buyer's relative risk aversion $1+24r/(1+r)$, $r=(2w/5)^{24}$, increases from $1$ toward $25$. Write $f(w)=(w-2)g(w)$ and $h=f'$.
\begin{theorem}[Number of clearing prices]\label{th:count}
There are two thresholds
\[
 1.8703972029<C_-<1.8703972030,\qquad
 2.3698973609<C_+<2.3698973610 .
\]
There are exactly three distinct equilibrium prices for $C_-<C<C_+$, two at either endpoint and one for every other $C>1$. For $C=2$ each interval $(d,d+10^{-9})$ contains a price when $d$ is one of
\[
 1.045003757,\qquad 1.384631369,\qquad 1.653073041.
\]
\end{theorem}
\begin{proof}
\emph{First consider $C\ge4$, allowing any $\lambda$.} Logarithmic supply is nondecreasing since $\partial_pD_s=\E_s[2/w_s^2]>0$. Put $x=t(p-1)$, $z=t(2-p)$, $v=t(C-p)<2$. We use
\begin{equation}\label{eq:bounds}
 h>-.37\text{ on }[2,4],\quad h>.18\text{ on }[2,2.3],\quad h>.49\text{ on }(0,2].
\end{equation}
The last bound follows from $h\ge g(2)$ there. The others are certified in Section~\ref{sec:certificate}. For $C\ge23/3$ the first two outcomes in \eqref{eq:test} give the buyer a lower bound $.2(.49)+.4(.18)-.4(.37)>0$ including the tail, since $2/(C-1)\le.3$. The seller test holds for every cap.

At any clearing pair $-\partial_pD_b=\E_b h(w_b)$. The same bound works if $z\le.3$. Otherwise $3z+2x\le v<2$, and the buyer condition $\E_b f(w_b)=0$ gives
\[
 x/(2-x)\ge -f(2-x)\ge2f(2+z),\qquad x\ge l(z):=\frac{4f(2+z)}{1+2f(2+z)} .
\]
On $[.42,.67]$, $3z+2l(z)>2$, so $z<.42$. All later outcomes give wealth at least $2+3z+2x>2.9$. Using $h>-.15$ on $[2,2.42]$ and $h>-.07$ on $[2.9,4]$ gives $\E_b h>.2(.49)-.4(.15)-.4(.07)>0$. Thus at every clearing price excess demand crosses downwards by continuity, nondecreasing supply and strict decrease of $D_b$ in quantity. There can be only one zero.

\emph{Return to $\lambda=0$ and $1<C\le4$.} Put $T=2/C$ and $p_0=1+.005(C-1)$. For $1<p\le p_0$, $D_b(T,p)>0$. Indeed the loss in state one contributes in absolute value at most $.2(.005)(C-1)(.51)$ since $w_1\ge1.99$. In state two $w_2\le3$, $g(3)>.0041$ and $Y(2)-p\ge(.985/3)(C-1)$. Its contribution alone exceeds that loss. Thus demand exceeds supply there. For $p\ge p_0$, supply equals $T$, since
\[
 D_s(T,p_0)\ge(C-1)\left(\frac{.999(.005)}{2.01}-.001\,\frac C2\right)>0 .
\]
Here seller wealth is at least $2/C$. Hence every equilibrium in this range clears at the cap.
Set $x=T(p-1)$ and use the following two parameterizations of $5T D_b(T,p)$.
\begin{equation}\label{eq:F}
\begin{aligned}
 F_1(q,x)&=f(2-x)+4f(2+q-x),&& q=2-2/C,\quad 1<C\le2,\\
 F_2(q,x)&=f(2-x)+2f(2+q-x)+2f(4-q-x),&& q=2/C,\quad 2\le C\le4 .
\end{aligned}
\end{equation}
The equations agree at $q=1$. On $0\le x\le1.5$ all wealths are positive, the signs at the endpoints are $+,-$, and all roots satisfy $1<p<C$ since $x\ge T(C-1)$ gives a strictly negative sum. Thus the roots correspond exactly to clearing prices.

Lemma~\ref{lem:cert} gives one double root in each family. There $F_{xx}>0$ and $F_q<0$. By the implicit function theorem applied to $F=0$, locally $q$ is a function of $x$ with a strict nondegenerate minimum. Two roots appear as $q$ increases through this value. Elsewhere all roots are simple, so their number is locally constant by compactness and the endpoint signs. For $F_1$ at small positive $q$ all wealths are below $2.3$ and $F_{1,x}<0$. For $F_2$ at $q=1/2$ uniqueness follows from the $C\ge4$ case. As $C$ increases, the first parameter increases and the second decreases. This gives the stated counts. Direct substitution in $F_1(1,p-1)$ gives opposite signs at the ends of each reported price interval.
\end{proof}
\subsection*{Why the prices bend at \texorpdfstring{$C=2$}{C=2}}
\begin{figure}[ht]
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(385,169)(-31,-25)
\footnotesize
\color{ink!6}\put(114.82,0){\rule{154.85pt}{132pt}}
\linethickness{0.35pt}
\color{black!20}\Line(0,0.0)(341,0.0)\color{black}\put(-6,0.0){\makebox(0,0)[r]{$1.0$}}
\color{black!20}\Line(0,33.0)(341,33.0)\color{black}\put(-6,33.0){\makebox(0,0)[r]{$1.2$}}
\color{black!20}\Line(0,66.0)(341,66.0)\color{black}\put(-6,66.0){\makebox(0,0)[r]{$1.4$}}
\color{black!20}\Line(0,99.0)(341,99.0)\color{black}\put(-6,99.0){\makebox(0,0)[r]{$1.6$}}
\color{black!20}\Line(0,132.0)(341,132.0)\color{black}\put(-6,132.0){\makebox(0,0)[r]{$1.8$}}
\color{black}\put(0.00,-10){\makebox(0,0){$1.5$}}
\color{ink!42}\Line(114.82,0)(114.82,132)
\color{black}\put(114.82,-10){\makebox(0,0){$C_-$}}
\color{black}\put(155.00,-10){\makebox(0,0){$2$}}
\color{ink!42}\Line(269.67,0)(269.67,132)
\color{black}\put(269.67,-10){\makebox(0,0){$C_+$}}
\color{black}\put(341.00,-10){\makebox(0,0){$2.6$}}
\color{ink!55}\linethickness{0.5pt}
\Line(155,0)(155,3)
\Line(155,6)(155,9)
\Line(155,12)(155,15)
\Line(155,18)(155,21)
\Line(155,24)(155,27)
\Line(155,30)(155,33)
\Line(155,36)(155,39)
\Line(155,42)(155,45)
\Line(155,48)(155,51)
\Line(155,54)(155,57)
\Line(155,60)(155,63)
\Line(155,66)(155,69)
\Line(155,72)(155,75)
\Line(155,78)(155,81)
\Line(155,84)(155,87)
\Line(155,90)(155,93)
\Line(155,96)(155,99)
\Line(155,102)(155,105)
\Line(155,108)(155,111)
\Line(155,114)(155,117)
\Line(155,120)(155,123)
\Line(155,126)(155,129)
\color{black}\put(-6,141){\makebox(0,0)[r]{$p$}}\put(350,0){\makebox(0,0){$C$}}
\put(0,-23){\makebox(115,0){One price}}\put(115,-23){\makebox(155,0){Three prices}}\put(270,-23){\makebox(71,0){One price}}
\color{black!65}\Line(0,0)(341,0)\Line(0,0)(0,132)
\linethickness{1.4pt}\color{ink}
\polyline(0.0000,60.0575)(0.0084,60.0604)(0.0335,60.0693)(0.0753,60.0841)(0.1338,60.1047)(0.2091,60.1313)%
(0.3010,60.1637)(0.4096,60.2021)(0.5347,60.2462)(0.6765,60.2962)(0.8348,60.3521)(1.0096,60.4137)%
(1.2008,60.4812)(1.4084,60.5543)(1.6324,60.6333)(1.8726,60.7179)(2.1290,60.8082)(2.4015,60.9041)%
(2.6900,61.0057)(2.9945,61.1128)(3.3149,61.2255)(3.6510,61.3437)(4.0028,61.4673)(4.3702,61.5963)%
(4.7530,61.7308)(5.1512,61.8705)(5.5646,62.0155)(5.9932,62.1657)(6.4367,62.3211)(6.8951,62.4816)%
(7.3682,62.6472)(7.8559,62.8177)(8.3580,62.9933)(8.8744,63.1737)(9.4050,63.3589)(9.9496,63.5488)%
(10.5080,63.7435)(11.0801,63.9428)(11.6657,64.1466)(12.2647,64.3549)(12.8768,64.5677)(13.5018,64.7848)%
(14.1397,65.0061)(14.7902,65.2316)(15.4531,65.4613)(16.1283,65.6949)(16.8155,65.9326)(17.5145,66.1741)%
(18.2251,66.4194)(18.9472,66.6684)(19.6805,66.9210)(20.4247,67.1772)(21.1798,67.4368)(21.9454,67.6998)%
(22.7214,67.9661)(23.5075,68.2355)(24.3034,68.5081)(25.1091,68.7836)(25.9241,69.0621)(26.7483,69.3434)%
(27.5814,69.6274)(28.4233,69.9141)(29.2736,70.2033)(30.1321,70.4949)(30.9985,70.7889)(31.8726,71.0852)%
(32.7542,71.3836)(33.6430,71.6841)(34.5387,71.9865)(35.4411,72.2908)(36.3499,72.5968)(37.2648,72.9045)%
(38.1856,73.2138)(39.1120,73.5246)(40.0437,73.8367)(40.9805,74.1501)(41.9221,74.4646)(42.8682,74.7802)%
(43.8185,75.0968)(44.7728,75.4142)(45.7308,75.7325)(46.6922,76.0513)(47.6567,76.3708)(48.6241,76.6907)%
(49.5940,77.0109)(50.5662,77.3315)(51.5404,77.6522)(52.5163,77.9729)(53.4936,78.2937)(54.4721,78.6143)%
(55.4515,78.9346)(56.4314,79.2547)(57.4116,79.5743)(58.3917,79.8934)(59.3716,80.2119)(60.3510,80.5297)%
(61.3295,80.8467)(62.3068,81.1628)(63.2827,81.4779)(64.2569,81.7919)(65.2291,82.1047)(66.1990,82.4162)%
(67.1664,82.7264)(68.1309,83.0352)(69.0923,83.3424)(70.0503,83.6480)(71.0046,83.9518)(71.9549,84.2539)%
(72.9010,84.5541)(73.8426,84.8523)(74.7794,85.1485)(75.7111,85.4425)(76.6375,85.7343)(77.5583,86.0239)%
(78.4732,86.3110)(79.3820,86.5957)(80.2844,86.8779)(81.1801,87.1575)(82.0689,87.4344)(82.9505,87.7085)%
(83.8246,87.9799)(84.6910,88.2483)(85.5495,88.5138)(86.3998,88.7763)(87.2417,89.0357)(88.0748,89.2919)%
(88.8990,89.5449)(89.7141,89.7946)(90.5197,90.0410)(91.3156,90.2840)(92.1017,90.5235)(92.8777,90.7595)%
(93.6433,90.9919)(94.3984,91.2207)(95.1426,91.4459)(95.8759,91.6673)(96.5980,91.8849)(97.3086,92.0987)%
(98.0076,92.3086)(98.6948,92.5147)(99.3700,92.7167)(100.0329,92.9147)(100.6834,93.1087)(101.3213,93.2987)%
(101.9463,93.4845)(102.5584,93.6661)(103.1574,93.8435)(103.7430,94.0167)(104.3151,94.1856)(104.8735,94.3503)%
(105.4181,94.5106)(105.9487,94.6666)(106.4651,94.8181)(106.9672,94.9653)(107.4549,95.1080)(107.9280,95.2462)%
(108.3864,95.3800)(108.8299,95.5093)(109.2585,95.6340)(109.6719,95.7542)(110.0701,95.8698)(110.4529,95.9808)%
(110.8203,96.0872)(111.1721,96.1890)(111.5082,96.2861)(111.8286,96.3786)(112.1331,96.4665)(112.4216,96.5496)%
(112.6941,96.6281)(112.9505,96.7018)(113.1907,96.7709)(113.4147,96.8352)(113.6223,96.8948)(113.8135,96.9497)%
(113.9883,96.9998)(114.1466,97.0451)(114.2884,97.0857)(114.4135,97.1216)(114.5221,97.1526)(114.6140,97.1789)%
(114.6893,97.2004)(114.7478,97.2172)(114.7896,97.2291)(114.8147,97.2363)(114.8231,97.2387)
\polyline(114.8231,23.6517)(114.8261,23.4344)(114.8349,23.2204)(114.8495,23.0077)(114.8700,22.7966)(114.8963,22.5872)%
(114.9285,22.3794)(114.9665,22.1733)(115.0103,21.9690)(115.0599,21.7663)(115.1153,21.5653)(115.1764,21.3660)%
(115.2433,21.1684)(115.3160,20.9726)(115.3943,20.7785)(115.4784,20.5860)(115.5681,20.3953)(115.6634,20.2063)%
(115.7644,20.0191)(115.8710,19.8335)(115.9831,19.6497)(116.1007,19.4676)(116.2238,19.2872)(116.3523,19.1085)%
(116.4863,18.9315)(116.6256,18.7562)(116.7702,18.5827)(116.9202,18.4108)(117.0754,18.2406)(117.2358,18.0722)%
(117.4013,17.9054)(117.5719,17.7403)(117.7476,17.5769)(117.9284,17.4152)(118.1140,17.2552)(118.3046,17.0968)%
(118.4999,16.9401)(118.7001,16.7850)(118.9050,16.6316)(119.1146,16.4799)(119.3288,16.3298)(119.5475,16.1813)%
(119.7707,16.0345)(119.9983,15.8893)(120.2302,15.7457)(120.4665,15.6037)(120.7069,15.4633)(120.9515,15.3244)%
(121.2002,15.1872)(121.4528,15.0516)(121.7094,14.9175)(121.9698,14.7850)(122.2340,14.6540)(122.5019,14.5246)%
(122.7734,14.3967)(123.0485,14.2703)(123.3270,14.1455)(123.6089,14.0221)(123.8941,13.9003)(124.1824,13.7799)%
(124.4740,13.6610)(124.7685,13.5436)(125.0660,13.4277)(125.3664,13.3132)(125.6696,13.2001)(125.9755,13.0885)%
(126.2839,12.9783)(126.5949,12.8695)(126.9083,12.7621)(127.2241,12.6561)(127.5421,12.5515)(127.8622,12.4483)%
(128.1844,12.3464)(128.5085,12.2459)(128.8345,12.1467)(129.1623,12.0488)(129.4918,11.9523)(129.8228,11.8571)%
(130.1554,11.7632)(130.4893,11.6705)(130.8245,11.5792)(131.1609,11.4891)(131.4984,11.4003)(131.8368,11.3127)%
(132.1762,11.2264)(132.5164,11.1413)(132.8573,11.0575)(133.1987,10.9748)(133.5407,10.8933)(133.8831,10.8131)%
(134.2257,10.7340)(134.5686,10.6561)(134.9116,10.5793)(135.2546,10.5037)(135.5974,10.4292)(135.9401,10.3559)%
(136.2825,10.2837)(136.6244,10.2126)(136.9659,10.1426)(137.3068,10.0737)(137.6470,10.0058)(137.9863,9.9391)%
(138.3248,9.8734)(138.6623,9.8088)(138.9987,9.7452)(139.3339,9.6827)(139.6678,9.6212)(140.0003,9.5607)%
(140.3314,9.5012)(140.6608,9.4427)(140.9886,9.3852)(141.3146,9.3287)(141.6388,9.2732)(141.9610,9.2186)%
(142.2811,9.1651)(142.5991,9.1124)(142.9148,9.0607)(143.2282,9.0100)(143.5392,8.9601)(143.8477,8.9112)%
(144.1536,8.8632)(144.4567,8.8161)(144.7571,8.7699)(145.0546,8.7246)(145.3492,8.6802)(145.6407,8.6367)%
(145.9291,8.5940)(146.2143,8.5522)(146.4962,8.5112)(146.7747,8.4711)(147.0497,8.4319)(147.3212,8.3934)%
(147.5891,8.3558)(147.8533,8.3191)(148.1138,8.2831)(148.3703,8.2480)(148.6230,8.2136)(148.8717,8.1801)%
(149.1162,8.1473)(149.3567,8.1154)(149.5929,8.0842)(149.8249,8.0538)(150.0525,8.0241)(150.2757,7.9953)%
(150.4944,7.9672)(150.7086,7.9398)(150.9181,7.9133)(151.1230,7.8874)(151.3232,7.8623)(151.5186,7.8380)%
(151.7092,7.8143)(151.8948,7.7914)(152.0755,7.7693)(152.2512,7.7478)(152.4219,7.7271)(152.5874,7.7071)%
(152.7478,7.6878)(152.9030,7.6692)(153.0529,7.6513)(153.1976,7.6341)(153.3369,7.6176)(153.4709,7.6018)%
(153.5994,7.5867)(153.7225,7.5723)(153.8401,7.5586)(153.9522,7.5456)(154.0588,7.5332)(154.1597,7.5215)%
(154.2551,7.5105)(154.3448,7.5002)(154.4288,7.4906)(154.5072,7.4816)(154.5798,7.4733)(154.6467,7.4657)%
(154.7079,7.4587)(154.7633,7.4524)(154.8129,7.4468)(154.8567,7.4418)(154.8947,7.4375)(154.9268,7.4339)%
(154.9532,7.4309)(154.9737,7.4286)(154.9883,7.4269)(154.9971,7.4260)(155.0000,7.4256)
\polyline(114.8231,23.6517)(114.8261,23.8707)(114.8349,24.0897)(114.8495,24.3107)(114.8700,24.5334)(114.8963,24.7578)%
(114.9285,24.9839)(114.9665,25.2115)(115.0103,25.4408)(115.0599,25.6717)(115.1153,25.9041)(115.1764,26.1382)%
(115.2433,26.3738)(115.3160,26.6109)(115.3943,26.8496)(115.4784,27.0898)(115.5681,27.3316)(115.6634,27.5748)%
(115.7644,27.8195)(115.8710,28.0656)(115.9831,28.3132)(116.1007,28.5623)(116.2238,28.8127)(116.3523,29.0646)%
(116.4863,29.3178)(116.6256,29.5724)(116.7702,29.8284)(116.9202,30.0856)(117.0754,30.3442)(117.2358,30.6040)%
(117.4013,30.8652)(117.5719,31.1275)(117.7476,31.3911)(117.9284,31.6558)(118.1140,31.9218)(118.3046,32.1889)%
(118.4999,32.4571)(118.7001,32.7264)(118.9050,32.9968)(119.1146,33.2682)(119.3288,33.5407)(119.5475,33.8141)%
(119.7707,34.0885)(119.9983,34.3639)(120.2302,34.6401)(120.4665,34.9173)(120.7069,35.1953)(120.9515,35.4741)%
(121.2002,35.7537)(121.4528,36.0341)(121.7094,36.3152)(121.9698,36.5970)(122.2340,36.8795)(122.5019,37.1626)%
(122.7734,37.4463)(123.0485,37.7306)(123.3270,38.0154)(123.6089,38.3007)(123.8941,38.5864)(124.1824,38.8726)%
(124.4740,39.1592)(124.7685,39.4461)(125.0660,39.7333)(125.3664,40.0209)(125.6696,40.3086)(125.9755,40.5966)%
(126.2839,40.8847)(126.5949,41.1729)(126.9083,41.4612)(127.2241,41.7496)(127.5421,42.0379)(127.8622,42.3263)%
(128.1844,42.6145)(128.5085,42.9026)(128.8345,43.1906)(129.1623,43.4783)(129.4918,43.7658)(129.8228,44.0530)%
(130.1554,44.3399)(130.4893,44.6264)(130.8245,44.9124)(131.1609,45.1980)(131.4984,45.4831)(131.8368,45.7676)%
(132.1762,46.0515)(132.5164,46.3347)(132.8573,46.6173)(133.1987,46.8991)(133.5407,47.1802)(133.8831,47.4603)%
(134.2257,47.7397)(134.5686,48.0180)(134.9116,48.2954)(135.2546,48.5718)(135.5974,48.8471)(135.9401,49.1213)%
(136.2825,49.3943)(136.6244,49.6661)(136.9659,49.9366)(137.3068,50.2058)(137.6470,50.4737)(137.9863,50.7401)%
(138.3248,51.0051)(138.6623,51.2686)(138.9987,51.5305)(139.3339,51.7908)(139.6678,52.0495)(140.0003,52.3064)%
(140.3314,52.5616)(140.6608,52.8150)(140.9886,53.0665)(141.3146,53.3162)(141.6388,53.5639)(141.9610,53.8096)%
(142.2811,54.0532)(142.5991,54.2947)(142.9148,54.5341)(143.2282,54.7713)(143.5392,55.0063)(143.8477,55.2390)%
(144.1536,55.4693)(144.4567,55.6973)(144.7571,55.9228)(145.0546,56.1458)(145.3492,56.3663)(145.6407,56.5843)%
(145.9291,56.7996)(146.2143,57.0122)(146.4962,57.2221)(146.7747,57.4293)(147.0497,57.6337)(147.3212,57.8352)%
(147.5891,58.0338)(147.8533,58.2295)(148.1138,58.4222)(148.3703,58.6119)(148.6230,58.7985)(148.8717,58.9820)%
(149.1162,59.1623)(149.3567,59.3394)(149.5929,59.5133)(149.8249,59.6840)(150.0525,59.8513)(150.2757,60.0152)%
(150.4944,60.1758)(150.7086,60.3329)(150.9181,60.4866)(151.1230,60.6367)(151.3232,60.7833)(151.5186,60.9263)%
(151.7092,61.0658)(151.8948,61.2015)(152.0755,61.3336)(152.2512,61.4620)(152.4219,61.5866)(152.5874,61.7075)%
(152.7478,61.8245)(152.9030,61.9378)(153.0529,62.0471)(153.1976,62.1526)(153.3369,62.2541)(153.4709,62.3517)%
(153.5994,62.4454)(153.7225,62.5350)(153.8401,62.6206)(153.9522,62.7022)(154.0588,62.7798)(154.1597,62.8533)%
(154.2551,62.9226)(154.3448,62.9879)(154.4288,63.0490)(154.5072,63.1060)(154.5798,63.1588)(154.6467,63.2075)%
(154.7079,63.2519)(154.7633,63.2922)(154.8129,63.3282)(154.8567,63.3600)(154.8947,63.3877)(154.9268,63.4110)%
(154.9532,63.4302)(154.9737,63.4450)(154.9883,63.4557)(154.9971,63.4620)(155.0000,63.4642)
\polyline(114.8231,97.2387)(114.8261,97.2396)(114.8349,97.2421)(114.8495,97.2463)(114.8700,97.2521)(114.8963,97.2596)%
(114.9285,97.2688)(114.9665,97.2797)(115.0103,97.2922)(115.0599,97.3064)(115.1153,97.3222)(115.1764,97.3396)%
(115.2433,97.3587)(115.3160,97.3795)(115.3943,97.4018)(115.4784,97.4258)(115.5681,97.4514)(115.6634,97.4786)%
(115.7644,97.5073)(115.8710,97.5377)(115.9831,97.5696)(116.1007,97.6031)(116.2238,97.6381)(116.3523,97.6747)%
(116.4863,97.7127)(116.6256,97.7523)(116.7702,97.7934)(116.9202,97.8360)(117.0754,97.8800)(117.2358,97.9255)%
(117.4013,97.9724)(117.5719,98.0208)(117.7476,98.0705)(117.9284,98.1216)(118.1140,98.1741)(118.3046,98.2280)%
(118.4999,98.2831)(118.7001,98.3396)(118.9050,98.3974)(119.1146,98.4564)(119.3288,98.5167)(119.5475,98.5782)%
(119.7707,98.6410)(119.9983,98.7049)(120.2302,98.7700)(120.4665,98.8362)(120.7069,98.9036)(120.9515,98.9721)%
(121.2002,99.0416)(121.4528,99.1122)(121.7094,99.1838)(121.9698,99.2564)(122.2340,99.3300)(122.5019,99.4046)%
(122.7734,99.4801)(123.0485,99.5564)(123.3270,99.6337)(123.6089,99.7118)(123.8941,99.7908)(124.1824,99.8705)%
(124.4740,99.9510)(124.7685,100.0323)(125.0660,100.1143)(125.3664,100.1969)(125.6696,100.2803)(125.9755,100.3642)%
(126.2839,100.4488)(126.5949,100.5340)(126.9083,100.6197)(127.2241,100.7060)(127.5421,100.7927)(127.8622,100.8799)%
(128.1844,100.9675)(128.5085,101.0556)(128.8345,101.1441)(129.1623,101.2328)(129.4918,101.3220)(129.8228,101.4114)%
(130.1554,101.5011)(130.4893,101.5910)(130.8245,101.6812)(131.1609,101.7715)(131.4984,101.8620)(131.8368,101.9526)%
(132.1762,102.0433)(132.5164,102.1340)(132.8573,102.2249)(133.1987,102.3157)(133.5407,102.4065)(133.8831,102.4973)%
(134.2257,102.5880)(134.5686,102.6785)(134.9116,102.7690)(135.2546,102.8593)(135.5974,102.9495)(135.9401,103.0394)%
(136.2825,103.1291)(136.6244,103.2185)(136.9659,103.3076)(137.3068,103.3965)(137.6470,103.4849)(137.9863,103.5730)%
(138.3248,103.6608)(138.6623,103.7481)(138.9987,103.8349)(139.3339,103.9213)(139.6678,104.0072)(140.0003,104.0926)%
(140.3314,104.1774)(140.6608,104.2617)(140.9886,104.3454)(141.3146,104.4285)(141.6388,104.5109)(141.9610,104.5927)%
(142.2811,104.6738)(142.5991,104.7543)(142.9148,104.8339)(143.2282,104.9129)(143.5392,104.9911)(143.8477,105.0685)%
(144.1536,105.1451)(144.4567,105.2209)(144.7571,105.2958)(145.0546,105.3699)(145.3492,105.4431)(145.6407,105.5154)%
(145.9291,105.5868)(146.2143,105.6573)(146.4962,105.7268)(146.7747,105.7954)(147.0497,105.8630)(147.3212,105.9296)%
(147.5891,105.9951)(147.8533,106.0597)(148.1138,106.1232)(148.3703,106.1856)(148.6230,106.2470)(148.8717,106.3073)%
(149.1162,106.3665)(149.3567,106.4246)(149.5929,106.4816)(149.8249,106.5375)(150.0525,106.5922)(150.2757,106.6457)%
(150.4944,106.6981)(150.7086,106.7494)(150.9181,106.7994)(151.1230,106.8482)(151.3232,106.8959)(151.5186,106.9423)%
(151.7092,106.9875)(151.8948,107.0315)(152.0755,107.0742)(152.2512,107.1157)(152.4219,107.1560)(152.5874,107.1950)%
(152.7478,107.2327)(152.9030,107.2692)(153.0529,107.3043)(153.1976,107.3382)(153.3369,107.3708)(153.4709,107.4022)%
(153.5994,107.4322)(153.7225,107.4609)(153.8401,107.4883)(153.9522,107.5144)(154.0588,107.5392)(154.1597,107.5626)%
(154.2551,107.5848)(154.3448,107.6056)(154.4288,107.6250)(154.5072,107.6432)(154.5798,107.6600)(154.6467,107.6755)%
(154.7079,107.6896)(154.7633,107.7024)(154.8129,107.7139)(154.8567,107.7240)(154.8947,107.7328)(154.9268,107.7402)%
(154.9532,107.7463)(154.9737,107.7510)(154.9883,107.7544)(154.9971,107.7564)(155.0000,107.7571)
\polyline(155.0000,7.4256)(155.0084,7.4257)(155.0334,7.4260)(155.0752,7.4265)(155.1337,7.4272)(155.2088,7.4282)%
(155.3006,7.4293)(155.4090,7.4306)(155.5340,7.4322)(155.6756,7.4340)(155.8337,7.4361)(156.0082,7.4384)%
(156.1992,7.4410)(156.4065,7.4439)(156.6302,7.4471)(156.8701,7.4506)(157.1261,7.4544)(157.3982,7.4586)%
(157.6864,7.4631)(157.9905,7.4680)(158.3104,7.4733)(158.6461,7.4791)(158.9974,7.4852)(159.3643,7.4919)%
(159.7466,7.4990)(160.1443,7.5067)(160.5571,7.5148)(160.9851,7.5236)(161.4280,7.5329)(161.8858,7.5428)%
(162.3582,7.5534)(162.8453,7.5647)(163.3467,7.5766)(163.8625,7.5892)(164.3923,7.6026)(164.9362,7.6168)%
(165.4939,7.6318)(166.0652,7.6476)(166.6500,7.6643)(167.2481,7.6819)(167.8594,7.7004)(168.4836,7.7198)%
(169.1206,7.7402)(169.7702,7.7617)(170.4323,7.7842)(171.1065,7.8077)(171.7928,7.8324)(172.4908,7.8582)%
(173.2005,7.8852)(173.9216,7.9134)(174.6539,7.9428)(175.3972,7.9734)(176.1512,8.0054)(176.9158,8.0386)%
(177.6907,8.0733)(178.4758,8.1093)(179.2706,8.1467)(180.0752,8.1855)(180.8891,8.2259)(181.7122,8.2677)%
(182.5442,8.3111)(183.3849,8.3560)(184.2341,8.4026)(185.0914,8.4507)(185.9567,8.5005)(186.8296,8.5520)%
(187.7100,8.6052)(188.5976,8.6602)(189.4921,8.7169)(190.3933,8.7754)(191.3008,8.8358)(192.2145,8.8980)%
(193.1341,8.9621)(194.0592,9.0281)(194.9897,9.0961)(195.9252,9.1660)(196.8655,9.2379)(197.8103,9.3119)%
(198.7594,9.3879)(199.7124,9.4660)(200.6691,9.5462)(201.6292,9.6285)(202.5924,9.7130)(203.5585,9.7997)%
(204.5271,9.8886)(205.4980,9.9797)(206.4709,10.0732)(207.4454,10.1689)(208.4215,10.2669)(209.3986,10.3673)%
(210.3766,10.4700)(211.3552,10.5751)(212.3341,10.6827)(213.3129,10.7927)(214.2915,10.9052)(215.2695,11.0201)%
(216.2467,11.1376)(217.2227,11.2576)(218.1973,11.3802)(219.1702,11.5053)(220.1411,11.6331)(221.1097,11.7635)%
(222.0757,11.8966)(223.0389,12.0323)(223.9990,12.1707)(224.9557,12.3119)(225.9087,12.4558)(226.8578,12.6024)%
(227.8026,12.7518)(228.7429,12.9040)(229.6785,13.0591)(230.6089,13.2170)(231.5341,13.3777)(232.4536,13.5413)%
(233.3673,13.7078)(234.2749,13.8773)(235.1760,14.0496)(236.0705,14.2249)(236.9581,14.4032)(237.8385,14.5844)%
(238.7115,14.7686)(239.5768,14.9559)(240.4341,15.1462)(241.2832,15.3395)(242.1239,15.5358)(242.9560,15.7353)%
(243.7791,15.9378)(244.5930,16.1434)(245.3975,16.3521)(246.1924,16.5639)(246.9774,16.7788)(247.7523,16.9969)%
(248.5169,17.2181)(249.2710,17.4425)(250.0142,17.6700)(250.7465,17.9008)(251.4676,18.1346)(252.1773,18.3717)%
(252.8754,18.6120)(253.5616,18.8554)(254.2359,19.1021)(254.8979,19.3519)(255.5475,19.6050)(256.1845,19.8613)%
(256.8088,20.1207)(257.4200,20.3834)(258.0182,20.6493)(258.6030,20.9184)(259.1743,21.1908)(259.7320,21.4663)%
(260.2758,21.7450)(260.8057,22.0269)(261.3214,22.3121)(261.8229,22.6004)(262.3099,22.8919)(262.7824,23.1865)%
(263.2402,23.4844)(263.6831,23.7854)(264.1110,24.0895)(264.5239,24.3968)(264.9215,24.7072)(265.3039,25.0207)%
(265.6707,25.3373)(266.0221,25.6570)(266.3577,25.9798)(266.6777,26.3056)(266.9817,26.6344)(267.2699,26.9663)%
(267.5420,27.3011)(267.7981,27.6389)(268.0380,27.9796)(268.2616,28.3233)(268.4690,28.6698)(268.6599,29.0192)%
(268.8345,29.3715)(268.9926,29.7265)(269.1341,30.0843)(269.2591,30.4449)(269.3676,30.8081)(269.4594,31.1740)%
(269.5345,31.5426)(269.5930,31.9137)(269.6347,32.2873)(269.6598,32.6631)(269.6682,33.0425)
\polyline(155.0000,63.4642)(155.0084,63.4650)(155.0334,63.4676)(155.0752,63.4719)(155.1337,63.4778)(155.2088,63.4855)%
(155.3006,63.4948)(155.4090,63.5058)(155.5340,63.5184)(155.6756,63.5327)(155.8337,63.5485)(156.0082,63.5659)%
(156.1992,63.5849)(156.4065,63.6054)(156.6302,63.6273)(156.8701,63.6507)(157.1261,63.6755)(157.3982,63.7016)%
(157.6864,63.7290)(157.9905,63.7577)(158.3104,63.7877)(158.6461,63.8188)(158.9974,63.8510)(159.3643,63.8842)%
(159.7466,63.9185)(160.1443,63.9537)(160.5571,63.9898)(160.9851,64.0267)(161.4280,64.0644)(161.8858,64.1027)%
(162.3582,64.1417)(162.8453,64.1812)(163.3467,64.2212)(163.8625,64.2616)(164.3923,64.3024)(164.9362,64.3434)%
(165.4939,64.3845)(166.0652,64.4258)(166.6500,64.4671)(167.2481,64.5084)(167.8594,64.5495)(168.4836,64.5904)%
(169.1206,64.6310)(169.7702,64.6711)(170.4323,64.7108)(171.1065,64.7500)(171.7928,64.7884)(172.4908,64.8261)%
(173.2005,64.8630)(173.9216,64.8989)(174.6539,64.9338)(175.3972,64.9676)(176.1512,65.0002)(176.9158,65.0314)%
(177.6907,65.0612)(178.4758,65.0895)(179.2706,65.1162)(180.0752,65.1411)(180.8891,65.1642)(181.7122,65.1854)%
(182.5442,65.2045)(183.3849,65.2215)(184.2341,65.2362)(185.0914,65.2485)(185.9567,65.2584)(186.8296,65.2657)%
(187.7100,65.2702)(188.5976,65.2719)(189.4921,65.2707)(190.3933,65.2664)(191.3008,65.2589)(192.2145,65.2481)%
(193.1341,65.2338)(194.0592,65.2160)(194.9897,65.1946)(195.9252,65.1693)(196.8655,65.1400)(197.8103,65.1067)%
(198.7594,65.0692)(199.7124,65.0274)(200.6691,64.9811)(201.6292,64.9302)(202.5924,64.8746)(203.5585,64.8141)%
(204.5271,64.7487)(205.4980,64.6781)(206.4709,64.6022)(207.4454,64.5210)(208.4215,64.4342)(209.3986,64.3418)%
(210.3766,64.2437)(211.3552,64.1396)(212.3341,64.0295)(213.3129,63.9133)(214.2915,63.7908)(215.2695,63.6619)%
(216.2467,63.5266)(217.2227,63.3847)(218.1973,63.2361)(219.1702,63.0808)(220.1411,62.9186)(221.1097,62.7495)%
(222.0757,62.5733)(223.0389,62.3902)(223.9990,62.1999)(224.9557,62.0024)(225.9087,61.7977)(226.8578,61.5858)%
(227.8026,61.3667)(228.7429,61.1404)(229.6785,60.9068)(230.6089,60.6659)(231.5341,60.4179)(232.4536,60.1628)%
(233.3673,59.9005)(234.2749,59.6312)(235.1760,59.3550)(236.0705,59.0719)(236.9581,58.7820)(237.8385,58.4855)%
(238.7115,58.1824)(239.5768,57.8729)(240.4341,57.5571)(241.2832,57.2351)(242.1239,56.9072)(242.9560,56.5735)%
(243.7791,56.2341)(244.5930,55.8893)(245.3975,55.5392)(246.1924,55.1840)(246.9774,54.8239)(247.7523,54.4591)%
(248.5169,54.0897)(249.2710,53.7161)(250.0142,53.3384)(250.7465,52.9567)(251.4676,52.5714)(252.1773,52.1826)%
(252.8754,51.7905)(253.5616,51.3953)(254.2359,50.9972)(254.8979,50.5964)(255.5475,50.1932)(256.1845,49.7876)%
(256.8088,49.3800)(257.4200,48.9704)(258.0182,48.5591)(258.6030,48.1462)(259.1743,47.7320)(259.7320,47.3165)%
(260.2758,46.9001)(260.8057,46.4827)(261.3214,46.0646)(261.8229,45.6460)(262.3099,45.2269)(262.7824,44.8076)%
(263.2402,44.3881)(263.6831,43.9687)(264.1110,43.5494)(264.5239,43.1303)(264.9215,42.7117)(265.3039,42.2936)%
(265.6707,41.8761)(266.0221,41.4594)(266.3577,41.0435)(266.6777,40.6286)(266.9817,40.2147)(267.2699,39.8020)%
(267.5420,39.3906)(267.7981,38.9805)(268.0380,38.5718)(268.2616,38.1647)(268.4690,37.7591)(268.6599,37.3552)%
(268.8345,36.9531)(268.9926,36.5528)(269.1341,36.1543)(269.2591,35.7579)(269.3676,35.3634)(269.4594,34.9711)%
(269.5345,34.5809)(269.5930,34.1930)(269.6347,33.8073)(269.6598,33.4243)(269.6682,33.0425)
\polyline(155.0000,107.7571)(155.0084,107.7585)(155.0334,107.7629)(155.0752,107.7701)(155.1337,107.7803)(155.2088,107.7933)%
(155.3006,107.8091)(155.4090,107.8279)(155.5340,107.8494)(155.6756,107.8737)(155.8337,107.9008)(156.0082,107.9306)%
(156.1992,107.9631)(156.4065,107.9982)(156.6302,108.0360)(156.8701,108.0763)(157.1261,108.1191)(157.3982,108.1643)%
(157.6864,108.2120)(157.9905,108.2620)(158.3104,108.3143)(158.6461,108.3687)(158.9974,108.4254)(159.3643,108.4841)%
(159.7466,108.5448)(160.1443,108.6074)(160.5571,108.6719)(160.9851,108.7381)(161.4280,108.8060)(161.8858,108.8755)%
(162.3582,108.9466)(162.8453,109.0190)(163.3467,109.0928)(163.8625,109.1679)(164.3923,109.2440)(164.9362,109.3212)%
(165.4939,109.3994)(166.0652,109.4784)(166.6500,109.5582)(167.2481,109.6386)(167.8594,109.7195)(168.4836,109.8009)%
(169.1206,109.8826)(169.7702,109.9645)(170.4323,110.0465)(171.1065,110.1285)(171.7928,110.2103)(172.4908,110.2919)%
(173.2005,110.3732)(173.9216,110.4539)(174.6539,110.5341)(175.3972,110.6135)(176.1512,110.6921)(176.9158,110.7697)%
(177.6907,110.8463)(178.4758,110.9216)(179.2706,110.9955)(180.0752,111.0680)(180.8891,111.1389)(181.7122,111.2080)%
(182.5442,111.2752)(183.3849,111.3405)(184.2341,111.4036)(185.0914,111.4644)(185.9567,111.5228)(186.8296,111.5786)%
(187.7100,111.6318)(188.5976,111.6821)(189.4921,111.7294)(190.3933,111.7736)(191.3008,111.8146)(192.2145,111.8521)%
(193.1341,111.8861)(194.0592,111.9164)(194.9897,111.9428)(195.9252,111.9653)(196.8655,111.9836)(197.8103,111.9976)%
(198.7594,112.0072)(199.7124,112.0122)(200.6691,112.0125)(201.6292,112.0079)(202.5924,111.9983)(203.5585,111.9836)%
(204.5271,111.9635)(205.4980,111.9381)(206.4709,111.9070)(207.4454,111.8703)(208.4215,111.8277)(209.3986,111.7792)%
(210.3766,111.7247)(211.3552,111.6640)(212.3341,111.5969)(213.3129,111.5235)(214.2915,111.4437)(215.2695,111.3573)%
(216.2467,111.2642)(217.2227,111.1645)(218.1973,111.0580)(219.1702,110.9448)(220.1411,110.8248)(221.1097,110.6981)%
(222.0757,110.5645)(223.0389,110.4243)(223.9990,110.2773)(224.9557,110.1237)(225.9087,109.9636)(226.8578,109.7972)%
(227.8026,109.6244)(228.7429,109.4456)(229.6785,109.2608)(230.6089,109.0704)(231.5341,108.8745)(232.4536,108.6735)%
(233.3673,108.4675)(234.2749,108.2570)(235.1760,108.0423)(236.0705,107.8236)(236.9581,107.6015)(237.8385,107.3763)%
(238.7115,107.1483)(239.5768,106.9181)(240.4341,106.6861)(241.2832,106.4527)(242.1239,106.2183)(242.9560,105.9835)%
(243.7791,105.7485)(244.5930,105.5139)(245.3975,105.2802)(246.1924,105.0476)(246.9774,104.8167)(247.7523,104.5877)%
(248.5169,104.3611)(249.2710,104.1372)(250.0142,103.9163)(250.7465,103.6988)(251.4676,103.4848)(252.1773,103.2747)%
(252.8754,103.0686)(253.5616,102.8668)(254.2359,102.6694)(254.8979,102.4766)(255.5475,102.2885)(256.1845,102.1053)%
(256.8088,101.9270)(257.4200,101.7537)(258.0182,101.5855)(258.6030,101.4223)(259.1743,101.2643)(259.7320,101.1114)%
(260.2758,100.9636)(260.8057,100.8209)(261.3214,100.6833)(261.8229,100.5508)(262.3099,100.4233)(262.7824,100.3007)%
(263.2402,100.1831)(263.6831,100.0703)(264.1110,99.9624)(264.5239,99.8592)(264.9215,99.7607)(265.3039,99.6669)%
(265.6707,99.5775)(266.0221,99.4927)(266.3577,99.4124)(266.6777,99.3363)(266.9817,99.2647)(267.2699,99.1972)%
(267.5420,99.1339)(267.7981,99.0748)(268.0380,99.0198)(268.2616,98.9688)(268.4690,98.9217)(268.6599,98.8786)%
(268.8345,98.8394)(268.9926,98.8041)(269.1341,98.7725)(269.2591,98.7448)(269.3676,98.7208)(269.4594,98.7005)%
(269.5345,98.6840)(269.5930,98.6711)(269.6347,98.6619)(269.6598,98.6565)(269.6682,98.6546)
\polyline(269.6682,98.6546)(269.6734,98.6535)(269.6890,98.6500)(269.7150,98.6444)(269.7514,98.6364)(269.7981,98.6262)%
(269.8552,98.6137)(269.9226,98.5990)(270.0004,98.5821)(270.0885,98.5630)(270.1868,98.5417)(270.2954,98.5183)%
(270.4142,98.4927)(270.5432,98.4651)(270.6823,98.4353)(270.8315,98.4036)(270.9908,98.3698)(271.1601,98.3341)%
(271.3393,98.2965)(271.5285,98.2570)(271.7275,98.2157)(271.9363,98.1726)(272.1549,98.1277)(272.3831,98.0812)%
(272.6209,98.0330)(272.8683,97.9833)(273.1251,97.9320)(273.3914,97.8792)(273.6669,97.8251)(273.9516,97.7696)%
(274.2456,97.7128)(274.5485,97.6547)(274.8605,97.5955)(275.1813,97.5352)(275.5109,97.4739)(275.8492,97.4116)%
(276.1961,97.3483)(276.5515,97.2843)(276.9153,97.2194)(277.2874,97.1538)(277.6677,97.0876)(278.0560,97.0208)%
(278.4523,96.9535)(278.8564,96.8857)(279.2682,96.8175)(279.6876,96.7490)(280.1145,96.6802)(280.5488,96.6113)%
(280.9902,96.5422)(281.4388,96.4730)(281.8943,96.4038)(282.3567,96.3346)(282.8258,96.2655)(283.3014,96.1966)%
(283.7835,96.1278)(284.2718,96.0593)(284.7663,95.9912)(285.2668,95.9233)(285.7731,95.8559)(286.2851,95.7889)%
(286.8027,95.7223)(287.3257,95.6563)(287.8539,95.5909)(288.3872,95.5261)(288.9255,95.4619)(289.4685,95.3983)%
(290.0162,95.3355)(290.5683,95.2734)(291.1248,95.2121)(291.6854,95.1515)(292.2499,95.0918)(292.8183,95.0329)%
(293.3903,94.9748)(293.9658,94.9177)(294.5447,94.8614)(295.1266,94.8060)(295.7116,94.7515)(296.2993,94.6980)%
(296.8897,94.6454)(297.4825,94.5938)(298.0777,94.5431)(298.6749,94.4934)(299.2741,94.4446)(299.8751,94.3969)%
(300.4776,94.3501)(301.0816,94.3043)(301.6868,94.2594)(302.2930,94.2156)(302.9002,94.1727)(303.5080,94.1308)%
(304.1164,94.0898)(304.7252,94.0499)(305.3341,94.0108)(305.9430,93.9728)(306.5518,93.9356)(307.1602,93.8994)%
(307.7680,93.8641)(308.3752,93.8298)(308.9814,93.7963)(309.5867,93.7637)(310.1906,93.7320)(310.7932,93.7012)%
(311.3941,93.6713)(311.9933,93.6422)(312.5905,93.6139)(313.1857,93.5864)(313.7785,93.5598)(314.3689,93.5339)%
(314.9566,93.5088)(315.5416,93.4845)(316.1236,93.4609)(316.7024,93.4381)(317.2779,93.4160)(317.8499,93.3946)%
(318.4183,93.3739)(318.9829,93.3538)(319.5434,93.3345)(320.0999,93.3157)(320.6520,93.2977)(321.1997,93.2802)%
(321.7427,93.2633)(322.2810,93.2470)(322.8143,93.2313)(323.3426,93.2162)(323.8655,93.2016)(324.3831,93.1875)%
(324.8951,93.1740)(325.4015,93.1609)(325.9019,93.1484)(326.3964,93.1363)(326.8847,93.1247)(327.3668,93.1135)%
(327.8424,93.1028)(328.3115,93.0925)(328.7739,93.0826)(329.2294,93.0731)(329.6780,93.0640)(330.1195,93.0553)%
(330.5537,93.0470)(330.9806,93.0390)(331.4000,93.0313)(331.8118,93.0240)(332.2160,93.0169)(332.6122,93.0102)%
(333.0005,93.0038)(333.3808,92.9977)(333.7529,92.9919)(334.1167,92.9863)(334.4721,92.9810)(334.8190,92.9759)%
(335.1573,92.9711)(335.4869,92.9665)(335.8077,92.9622)(336.1197,92.9580)(336.4227,92.9541)(336.7166,92.9504)%
(337.0013,92.9468)(337.2769,92.9435)(337.5431,92.9403)(337.7999,92.9373)(338.0473,92.9345)(338.2851,92.9318)%
(338.5133,92.9293)(338.7319,92.9270)(338.9407,92.9247)(339.1397,92.9227)(339.3289,92.9207)(339.5081,92.9189)%
(339.6774,92.9172)(339.8367,92.9157)(339.9859,92.9142)(340.1250,92.9129)(340.2540,92.9117)(340.3728,92.9106)%
(340.4814,92.9096)(340.5797,92.9087)(340.6678,92.9079)(340.7456,92.9072)(340.8130,92.9066)(340.8701,92.9061)%
(340.9169,92.9057)(340.9532,92.9053)(340.9792,92.9051)(340.9948,92.9050)(341.0000,92.9049)
\color{accent}
\put(114.8231,23.6517){\circle*{5.2}}
\put(269.6682,33.0425){\circle*{5.2}}
\end{picture}\end{center}

\caption{Numerical solutions of \eqref{eq:F} with $\lambda=0$. The two lower prices meet at the orange dots. At the dashed line ($C=2$) the second-toss prize stops increasing. Section~\ref{sec:certificate} verifies the price counts.}\label{fig:folds}
\end{figure}
Read Figure~\ref{fig:folds} vertically. At $C_-$ and $C_+$ two prices coincide. At $C=2$ all three prices remain distinct. The kink records a change in which outcomes receive a higher payment.

Just below \$2, raising the cap improves the prize whenever the first toss is tails. Once the cap reaches \$2, a first head on the second toss pays exactly \$2, however much more is pledged. Only games lasting at least three tosses benefit. The buyer assigns probability $.4$ to each of $\{\tau=2\}$ and $\{\tau\ge3\}$. Thus the slope of expected delivery per ticket falls from $.8$ to $.4$. Under the fair coin the corresponding change is from $.5$ to $.25$.

The same change has different effects on the three prices. The lowest price has a strict local minimum at $C=2$. The middle price keeps rising, at less than one seventh of its previous rate. In this example the quantity $T=2/C$ falls smoothly throughout. All three prices clear the same quantity at a given cap.
\begin{center}
\begin{tabular}{@{}lrrr@{}}\toprule
 & Price at $C=2$ & Left slope & Right slope\\\midrule
Lowest & 1.045004 & $-0.212$ & $0.023$\\
Middle & 1.384631 & $1.365$ & $0.192$\\
Highest & 1.653073 & $0.433$ & $0.327$\\\bottomrule
\end{tabular}
\end{center}
To see why, recall that $x=T(p-1)$ is the buyer's total loss on a first-toss head. Put $x_0=p(2)-1$ on each branch and $D=h(2-x_0)+4h(3-x_0)$. All three roots are simple, so $D\ne0$. At $q=1$ both $x$-derivatives in \eqref{eq:F} equal $-D$, while $F_{1,q}=4h(3-x_0)$ and $F_{2,q}=0$. Differentiating $p=1+Cx/2$ on each side gives
\[
 p'(2^-)=\frac{x_0}{2}+\frac{2h(3-x_0)}{D},\qquad
 p'(2^+)=\frac{x_0}{2}.
\]
The cancellation on the right has an economic explanation. Relative to a first-toss head, the total extra payoffs in the two groups of wins, equally likely under the buyer's belief, are $2/C$ and $2-2/C$. They start equal and move in opposite directions. Their first-order effects on the buyer's condition cancel, leaving $x'(2^+)=0$. Just above two the price per ticket rises as the number of tickets falls, leaving the total first-toss loss unchanged to first order. This cancellation uses the specified beliefs and binding supply limit. The script verifies the rounded slopes by interval evaluation on the three price brackets of Theorem~\ref{th:count}.
\newpage
\section{Verification of the two thresholds}\label{sec:certificate}
\begin{lemma}\label{lem:cert}
On the rectangles $[0,1]\times[0,1.5]$ and $[.5,1]\times[0,1.5]$ respectively, each family in \eqref{eq:F} has exactly one solution to $F=F_x=0$. Both satisfy $F_{xx}>0$ and $F_q<0$. Their collateral levels lie in the intervals of Theorem~\ref{th:count}.
\end{lemma}
\begin{proof}[Computer-assisted proof]
With $r=(2w/5)^{24}$, $z=r/(1+r)$ and $A=2-24(w-2)z$,
\[
 h(w)=\frac{A}{w^2(1+r)},\qquad
 h'(w)=\frac{-24wz-576(w-2)z(1-z)-A(2+24z)}{w^3(1+r)}.
\]
Thus $-F_x$ and $F_{xx}$ are the same sums as in \eqref{eq:F} with $f$ replaced by $h$ and $h'$ respectively. Use the following exact decimal centers for $(q,x)$.
\begin{center}
\begin{tabular}{@{}crrr@{}}\toprule
Family & $q_0$ & $x_0$ & Exterior boxes\\\midrule
$F_1$ & 0.930708409480 & 0.153276223577 & 824\\
$F_2$ & 0.843918404642 & 0.169000890082 & 2061\\\bottomrule
\end{tabular}
\end{center}
The script \texttt{Collateral\_Funding\_Checks.py} uses intervals with integer endpoints in units of $10^{-30}$, rounding outwards at each operation. Draw the outer box of half-widths $(10^{-4},10^{-3})$ around each center. Its sides extended across the domain leave eight exterior rectangles. Bisect the longer side of each remaining rectangle (first coordinate in a tie) until the interval for $F$ or $F_x$ excludes zero. The last column gives the resulting numbers of terminal rectangles. These closed tiles and the outer box cover even their common boundaries. Section~\ref{sec:count} already excludes interior supply in this range for $\lambda=0$. One-dimensional bisection verifies the first two bounds in \eqref{eq:bounds} in 87 and 3 intervals, then the bounds on $3z+2l(z)$, $h$ on $[2,2.42]$ and $h$ on $[2.9,4]$ in 9, 7 and 11 intervals.

On each outer box direct interval evaluation gives $F_{xx}>0$ and $F_q<0$. Hence the minimum over its $x$-interval is strictly decreasing in $q$ and any stationary zero is unique. Within it take half-widths $(10^{-12},10^{-8})$, with the same center. On the two $x$-edges $F_x$ is respectively negative and positive. At the smaller $q$ endpoint the bound
\[
 F(q,x)\in F(q,x_0)+(x-x_0)F_x(q,[x_0-10^{-8},x_0+10^{-8}])
\]
is strictly positive throughout the inner interval. At the larger endpoint $F(q,x_0)<0$. For every inner $q$, strict convexity and the edge signs give a unique interior minimizer. The minimum is continuous by compactness, so it vanishes for some inner $q$. At that minimizer the exact derivative vanishes as well. The two endpoint evaluations use singleton intervals. Converting the inner $q$ intervals via $C=2/(2-q)$ and $C=2/q$ gives the claimed enclosures.
\end{proof}

\subsection*{Which prices merge?}
The same interval test gives $F_1(q,.45)>0$ on $[.93,1]$ and $F_2(q,.45)>0$ on $[.84,1]$, using two and eight subintervals respectively. At each threshold the double root lies below $.45$ and a simple root lies above it. The separating sign persists throughout the region with three roots, so only the lower pair merges. Since $p=1+x/T$, price and $x$ have the same order.

\subsection*{A direct check at \texorpdfstring{$C=2$}{C=2}}
Here $T=1$ and $x=p-1$. One can check multiplicity independently of the interval proof. Substituting into $F_1(1,x)=4(1-x)g(3-x)-xg(2-x)$ gives
\[
\begin{array}{c|rrrr}
 x&.01&.25&.55&.80\\\hline
 F_1(1,x)&+.012803&-.042283&+.075390&-.319193
\end{array}
\]
The entries are rounded to six places. The signs give at least three prices by continuity. Excluding additional prices and locating the endpoints of the entire interval require the preceding argument.

\subsection*{Reproducing the certificate}
Run \texttt{python3 Collateral\_Funding\_Checks.py} with Python 3.9 or later. The script regenerates the subdivisions using only the standard library. An unresolved sign stops the calculation with an error.
\newpage
\section{Pledging the sale proceeds}\label{sec:funding}
In Theorem~\ref{th:count} the seller finances the entire cap in advance. Can three prices still coexist if the seller may pledge part of the buyer's payment? Keep the agents fixed and vary $\lambda$. For $1<C\le2$ the only payments are $1$ and $C$, so the examples below depend on the St.~Petersburg tail only through $P_i(H)$.

\begin{scaling}
For $1<C\le2$, set $\pi=(p-1)/(C-1)$, $Q=t(C-1)$ and $r=(C-1)/(C-\lambda)$. For fixed agents, the pair $(\lambda,r)$ determines the normalized market.
\end{scaling}
\begin{proof}
Since $Y=1+(C-1)\mathbf1_H$, the buyer gains $Q(\mathbf1_H-\pi)$ and the seller loses the same amount. Substitution in the funding constraint gives $Q(1-\lambda r\pi)\le rW_s$. These payoffs and this bound determine both choices, subject to positive wealth.
\end{proof}
\begin{theorem}\label{th:pledge}
For every $0\le\lambda<1$ there are at least three prices at each cap in the band
\begin{equation}\label{eq:band}
 .9966\le d\le.997,\qquad r=\frac{d}{2+.3766\lambda},\qquad
 C=1+(1-\lambda)\frac{r}{1-r}.
\end{equation}
For $.95\le\lambda<1$, multiplicity is possible only if
\[
 \tfrac3{17}(1-\lambda)<C-1<4(1-\lambda).
\]
At $\lambda=1$ every $C>1$ has a unique price.
\end{theorem}
The certified band and the containing strip both have width of order $1-\lambda$ near one, since the two $r$ endpoints in \eqref{eq:band} have distinct limits in $(0,1)$. The band need not exhaust the multiplicity set. For each fixed $C>1$ uniqueness eventually holds.
\begin{proof}
\emph{Constructing three prices.}
Use $x=t(p-1)$ and $v=t(C-p)$ as before. At the funding cap,
\begin{equation}\label{eq:line}
 v=r(2+\lambda x)-x,\qquad r=\frac{C-1}{C-\lambda}.
\end{equation}
Indeed $t=(x+v)/(C-1)$ and $p=1+x/t$. The interval \eqref{eq:band} has $1<C<2$, since $0<r<1/2$. For $.01\le x\le.8$, we have $0<v<1$ by \eqref{eq:line}, and the seller prefers to supply the cap because
\[
 tD_s=.999\frac{x}{2+x}-.001\frac{v}{2-v}>0 .
\]
The buyer equation is $G(x)=f(2-x)+4f(2+v)=0$. The strict signs hold throughout the band.
\[
 \begin{array}{c|rrrr}
 x&.01&.36&.45&.8\\\hline
 G(x)&+&-&+&-\\
 \text{intervals checked}&1&7&8&1
 \end{array}
\]
For fixed $x$, the gain $d(2+\lambda x)/(2+.3766\lambda)-x$ is increasing in $d$ and monotone in $\lambda$, with derivative of sign $x-.3766$. The four corners therefore enclose its range, including the limiting value at $\lambda=1$. The script bisects this gain interval to certify the signs. Continuity gives three roots and $p=1+(C-1)x/[r(2+\lambda x)]$ is strictly increasing in $x$.

\emph{Excluding other regions near full pledgeability.}
Assume $\lambda\ge.95$ and allow $\lambda=1$. We may restrict to $C<4$ by Section~\ref{sec:count}. For $C\le2$ and $r\le.15$, $v\le r(2+\lambda x)-x\le.3$ even if the cap is slack. Then $\E_b h(w_b)>0$ by \eqref{eq:bounds}, giving uniqueness as before. We next show uniqueness for $C\le2$ and $r\ge.8$, and for all $2<C<4$. In the latter case $r\ge 1/(2-\lambda)\ge20/21$.

At any clearing pair in these regions with $t(\min(2,C)-p)>.3$, we have $v>1$. Indeed, if capped, $v=2r-(1-\lambda r)x\ge1.6-.24x>1$ since $x<2$. If interior and $v\le1$, the seller condition implies $.999x/(2+x)\le.001$, so $x<.003$. In the binary case the buyer's high state then outweighs the loss, since $f>.003$ on $[2.3,3]$. For $C>2$ the second outcome already outweighs the loss because $z=t(2-p)>.3$ and $z\le v$. 

For $C\le2$ this proves uniqueness by \eqref{eq:bounds} and $h>-.04$ on $[3,4]$, since $.49-4(.04)>0$. For $2<C<4$, \eqref{eq:bounds} suffices if $z\le.3$. If $z>.3$ and $h(2+z)\ge0$, we again have $\E_b h>0$ since $v>1$.

\newpage
\emph{The remaining case.} Consider $2<C<4$, $z>.3$ and $h(2+z)<0$. Parameterize the seller's supply by $x$, strictly increasing in price near any clearing pair because supply is positive and nondecreasing. Put $\alpha=1/(C-1)$, so $z=\alpha v-(1-\alpha)x$. Write $\alpha_Y=(Y-1)/(C-1)$ and $Z_Y=\alpha_Y v-(1-\alpha_Y)x$. On the interior branch implicit differentiation of $\E_s[Z_Y/(2-Z_Y)]=0$ gives
\[
 v'_{\rm int}=\frac{\E_s[(1-\alpha_Y)/(2-Z_Y)^2]}{\E_s[\alpha_Y/(2-Z_Y)^2]}>0,
 \qquad v'_{\rm cap}=\lambda r-1\ge-2/21 .
\]
The interior branch increases while the cap is nonincreasing. Supply follows the lower branch, with left slope $v'_{\rm int}$ and right slope $v'_{\rm cap}$ at a switch.

Write $h_1=h(2-x)$, $h_2=h(2+z)$ and $h_C=h(2+v)$. Differentiating $5tD_b=f(2-x)+2f(2+z)+2f(2+v)$ along supply gives
\[
 -h_1-2(1-\alpha)h_2+2v'(\alpha h_2+h_C).
\]
Here $-.04<h_C<0$ by the formula for $h$ and the interval bound. Since $v<2$ we have $\alpha\ge z/2$. The bound $x\ge l(z)$ in Section~\ref{sec:count} also holds here, giving
\[
 h_1\ge\frac{2}{(2-x)^2(1+.8^{24})}\ge
 m(z):=\frac{(1+2f(2+z))^2}{2(1+.8^{24})}.
\]
The script certifies $m(z)+2(1-z/2)h(2+z)>.10$ on $[.3,2]$ using 49 intervals. Since $\alpha h_2+h_C<0$ and $v'\ge-2/21$, the derivative on either branch, including both one-sided derivatives at a switch, is at most $-.10+4(.37+.04)/21<0$. Every clearing price is a downward crossing, which proves uniqueness. The remaining binary range $.15<r<.8$ gives the claimed strip when $\lambda<1$. At full pledgeability $r=1$.
\end{proof}

On the certified band $Q=r(2+\lambda x)$ stays bounded above and away from zero for the three constructed trades. As $\lambda\to1$, $p=1+(C-1)\pi\to1$ and $t=Q/(C-1)\to\infty$. The price gaps vanish, but the positions retain exposure to the binary outcome.
\begin{center}
\small\textsc{Table 3.} Prices and quantities as more proceeds can be pledged\par\smallskip
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$\lambda$ & $C$ & $p_1$ & $p_2$ & $p_3$ & $p_3-p_1$ & $t_1,\ t_2,\ t_3$\\\midrule
0 & 2 & 1.0450038 & 1.3846314 & 1.6530730 & .6080693 & 1,\ 1,\ 1\\
.8 & 1.152827 & 1.0326707 & 1.0581071 & 1.0861463 & .0534757 & 6.12,\ 6.53,\ 7.04\\
.95 & 1.036621 & 1.0109068 & 1.0141184 & 1.0186479 & .0077412 & 26.23,\ 27.32,\ 29.03\\
.99 & 1.007244 & 1.0023874 & 1.0028590 & 1.0034724 & .0010850 & 134.40,\ 138.76,\ 144.86\\
.999 & 1.0007226 & 1.0002442 & 1.0002882 & 1.0003392 & .0000951 & 1352.55,\ 1394.03,\ 1445.37\\\bottomrule
\end{tabular}
\end{center}
\noindent\footnotesize Three trades per row, ordered by price. The script rounds each entry separately after rational bisection.
\par\normalsize
\par\normalsize
\subsection*{What survives when the three prices approach one?}
In the last row the price spread is less than \$0.0001 per ticket. Yet the buyer's total loss $t(p-1)$ on a first-toss head is approximately \$0.33 at the lowest price and \$0.49 at the highest. Relative to initial wealth of \$2, the difference in exposure remains substantial.
The examples in Table~3 vary the cap with $\lambda$. For any fixed contract, uniqueness holds once a sufficiently large share of the sale proceeds can be pledged.

In each of these trades the buyer's gain equals the seller's loss. The two parties together have the same resources after settlement as before. What would a dollar of insurance be worth if the event that triggered payment also left the economy as a whole poorer?

\newpage
\section{Large gains and catastrophic losses}\label{sec:weitzman}

In the St.~Petersburg game each prize doubles as its probability halves. Every outcome therefore contributes the same amount to the expected monetary payoff. When the prize adds to aggregate consumption, the marginal utility of a dollar falls in precisely those states in which the prize is largest. The marginal valuation can then be finite.

Now suppose increasingly rare events bring consumption arbitrarily close to zero. Even a claim paying just one dollar in each such state can have infinite marginal value. The marginal utility of a dollar can grow fast enough to offset the decline in probability, just as the size of the prize does in the original game.

We return to Sections~\ref{sec:equilibrium} and~\ref{sec:upper} to ask when gains and losses both admit finite marginal valuations and when equilibrium also yields finite expected utility. We retain date-zero consumption units, use matching probabilities for gains and losses and allow bounded marginal utility at zero.

Weitzman \cite{Weitzman2009} studies extreme consumption losses, and Cato \cite{Cato2020} relates them to the St.~Petersburg game. For bounded utility and catastrophe see Arrow and Priebsch \cite{ArrowPriebsch2014}.

Ikefuji et al.\ \cite[Proposition~5.1 and its proof]{Ikefuji2015} trace the bounded-utility criterion to Menger \cite{Menger1934}. Their Proposition~5.3 treats the pricing kernel. Their test assumes nondecreasing relative and nonincreasing absolute risk aversion. For $0<\epsilon<a$, with $A(x)=-u''(x)/u'(x)$,
\[
 \int_\epsilon^a A(x)\,dx=\log u'(\epsilon)-\log u'(a).
\]
Thus integrability of $A$ near zero is equivalent to bounded marginal utility there. In our endowment family we test the lower tail directly, without monotonicity of either risk aversion index. We first derive the predictive tail used below, following the Student-$t$ example for constant relative risk aversion (CRRA) discussed by Geweke \cite{Geweke}.

\begin{proposition}[Predictive loss under variance uncertainty]\label{prop:bayesian}
Suppose proportional log-consumption loss $L$ is conditionally Gaussian, $L \mid \sigma^2 \sim \mathcal{N}(\mu, \sigma^2)$, where $\sigma^2$ has an inverse-gamma posterior with shape $\nu/2$ and scale $\nu s^2/2$ ($\nu,s>0$), using density proportional to $v^{-1-\nu/2}\exp(-\nu s^2/(2v))$ for $v>0$. Then the posterior predictive distribution of $L$ is a location-scale Student-$t$ distribution with $\nu$ degrees of freedom, and for every CRRA coefficient $\gamma > 0$,
\begin{equation}
\mathbb{E}\big[u'(W_0 e^{-L})\big] = W_0^{-\gamma} \mathbb{E}\big[e^{\gamma L}\big] = \infty.
\end{equation}
\end{proposition}

\begin{proof}
The normal mixture integrates a constant multiple of
\[
 \int_0^\infty v^{-(\nu+1)/2-1}
 \exp\left(-\frac{\nu s^2+(\ell-\mu)^2}{2v}\right)\,dv.
\]
Substituting $r=(\nu s^2+(\ell-\mu)^2)/(2v)$ gives the density
\[
 f(\ell)=\frac{\Gamma((\nu+1)/2)}{\sqrt{\nu\pi}\,s\,\Gamma(\nu/2)}
 \left(1+\frac{(\ell-\mu)^2}{\nu s^2}\right)^{-(\nu+1)/2}.
\]
Since $f(\ell)\sim B\ell^{-(\nu+1)}$ at positive infinity for a constant $B>0$, the integral of $e^{\gamma\ell}f(\ell)$ diverges for every $\gamma>0$.
\end{proof}

\subsection{From predictive losses to a discrete economy}
Integration of the density tail gives $P(L\ge x)\sim (B/\nu)x^{-\nu}$, by bounding the density above and below by $(1\pm\epsilon)B\ell^{-\nu-1}$ for large $\ell$. Let $q_n$ satisfy $P(L\ge q_n)=2^{-n}$. Substitution gives
\[
 q_n\sim(B/\nu)^{1/\nu}2^{n/\nu},\qquad \ell_n=\max(0,q_n),\qquad \ell_n/n\to\infty .
\]
These losses give a discrete example. Assigning conditional mass $2^{-n}$ to $\ell_n$ gives the same asymptotic growth in the loss levels and preserves divergence of every positive exponential moment. The resulting discrete law is an approximation to the continuous tail.

\newpage
\subsection{What has to be finite?}
Take $\Omega=\mathbb Z\setminus\{0\}$ and $P(\{n\})=P(\{-n\})=2^{-n-1}$ for $n\ge1$. Allow arbitrary finite nonnegative $Y_+(n)$ and $\ell_n$. Set
\[
 W(n)=W_0+\alpha Y_+(n),\qquad W(-n)=W_0 e^{-\ell_n},\qquad
 Z_-(-n)=1-e^{-\ell_n},
\]
where $\alpha>0$, $Y_+$ vanishes on negative states and $Z_-$ vanishes on positive states. Use the marginal valuation $\pi(f)=\beta\mathbb E_P[f u'(W)]/u'(W_0)$ and the utility assumptions of Section~\ref{sec:upper}. Universal existence below means existence separately for each endowment, with its own state prices.

For each endowment the density $M_W=\beta u'(W)/u'(W_0)$ changes with the outcome. We first ask for finite values of the two claims and the bond. We then ask for a supporting equilibrium with finite utility as in Theorem~\ref{thm:existence}. The second question can have a different answer even when every claim under consideration has finite marginal value.

\emph{Relation to earlier criteria.} Part (3) combines the bounded-utility test of Ikefuji et al.\ \cite[Proposition~5.1]{Ikefuji2015} with the lower-tail restriction on marginal utility. Menger's construction \cite[p.~468]{Menger1934} supplies the upper-tail necessity. Here the lower-tail restriction already bounds utility from below. Part (2) shows precisely what changes if we ask only for finite marginal values.

\begin{theorem}[Two tests for all endowments]\label{thm:twosided}
In the two-sided economy the following statements hold.
\begin{enumerate}
    \item \textbf{Constant relative risk aversion.} For marginal utility $u^\prime(W)=W^{-\gamma}$ ($\gamma>0$, including log utility at $\gamma=1$) and any loss sequence satisfying $\ell_n / n \to \infty$, both the bounded catastrophe-insurance price $\pi(Z_-)$ and the riskless bond price $\pi(\mathbf{1}_\Omega)$ diverge to $+\infty$. If $0 < \gamma < 1$, a continuum of upside claims also has $\pi(Y_+) = \infty$.
    \item \textbf{Universal finite marginal valuation.} Both $\pi(Y_+) < \infty$ and $\pi(Z_-) < \infty$ (together with $\pi(\mathbf{1}_\Omega) < \infty$) hold simultaneously for \emph{every} $Y_+ \in \mathcal L_+$ and \emph{every} downside sequence $\{\ell_n\}$ if and only if
    \begin{equation}\label{eq:joint_marginal}
    \sup_{W \ge W_0} W u'(W) < \infty \qquad \text{and} \qquad \sup_{0 < W \le W_0} u'(W) < \infty.
    \end{equation}
    \item \textbf{Universal full equilibrium.} An equilibrium as in Theorem~\ref{thm:existence} exists for every such endowment if and only if
    \begin{equation}\label{eq:joint_full}
    \sup_{W \ge W_0} u(W) < \infty \qquad \text{and} \qquad \sup_{0 < W \le W_0} u'(W) < \infty.
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For any $\gamma > 0$, $\ell_n / n \to \infty$ implies $\gamma \ell_n \ge (\ln 2 + 1)n$ and $1 - e^{-\ell_n} \ge 1/2$ for all $n \ge N$, so $\pi(\mathbf{1}_\Omega) \ge \pi(Z_-) \ge \frac{\beta}{4} \sum_{n=N}^{\infty} 2^{-n} e^{(\ln 2 + 1)n} = \infty$. For $0 < \gamma < 1$, Corollary~\ref{cor:rra_bounds} yields a continuum of upside claims with $\pi(Y_+) = \infty$.

(2) Apply Lemma~\ref{lem:uniform_gains} conditionally on positive states, multiplying the resulting value by $1/2$. Thus $\pi(Y_+) < \infty$ for all $Y_+ \in \mathcal L_+$ if and only if $\sup_{W \ge W_0} W u'(W) < \infty$. On the downside, if $K_- := \sup_{0 < W \le W_0} u'(W) < \infty$, then $\pi(Z_-) \le \pi(\mathbf{1}_\Omega) \le \frac{\beta K_-}{u'(W_0)} < \infty$ (since $u'(W) \le u'(W_0) \le K_-$ for $W \ge W_0$). Conversely, if $\sup_{0 < W \le W_0} u'(W) = \infty$, then $\lim_{W \downarrow 0} u'(W) = \infty$, so choosing $\ell_n \to \infty$ with $u'(W_0 e^{-\ell_n}) \ge 2^{n+1}$ and $1 - e^{-\ell_n} \ge 1/2$ yields $\pi(Z_-) \ge \frac{\beta}{2 u'(W_0)} \sum_{n=1}^{\infty} 2^{-n} 2^n = \infty$.

(3) By Theorem~\ref{thm:existence}, a full equilibrium exists if and only if $\E_P|u(W)|$ and $\E_P u'(W)$ are finite. Suppose $u$ is bounded above on $[W_0,\infty)$ and $K_-<\infty$. The mean value theorem gives, for $0<W\le W_0$,
\[
 0\le u(W_0)-u(W)\le K_-(W_0-W)\le K_- W_0.
\]
Thus $u$ is bounded on $(0,\infty)$, and concavity gives $u'(W)\le K_-$ everywhere. Both expectations are finite for every admissible endowment. Conversely, if $u$ is unbounded above, Menger's construction \cite{Menger1934} gives $Y_+$ with $\E_P u(W_0+\alpha Y_+)=\infty$. If $K_-=\infty$, part~(2) gives losses with $\E_P u'(W)=\infty$.
\end{proof}

\newpage
\subsection{How much does the distinction matter?}
Consider a simple change to logarithmic utility. Adding 0.1 inside the logarithm replaces $u'(w)=1/w$ by $1/(w+0.1)$. This change caps the marginal value of a dollar when consumption collapses. It preserves the slow growth of utility at large gains. The effect on the ordinary ticket is small, yet the implication for insurance against losses is decisive.

Set $W_0=\alpha=\beta=1$. The first numerical column below uses the original one-sided fair coin. In the two-sided economy the probability of each positive state is half its fair-coin probability. The last two columns ask whether the conditions in Theorem~\ref{thm:twosided} hold for every admissible endowment in that economy.
\begin{center}
\small
\textsc{Table 4.} Ticket values and the two universal tests\par\smallskip
\begin{tabular}{@{}lrrrrr@{}}\toprule
Utility & Ticket & $\sup\pi(Y_+)$ & $\sup M_W$ & Marginal & Equilibrium\\\midrule
$2\sqrt{w}$&1.453449&$\infty$&$\infty$&No&No\\
$\log w$&0.632250&0.5000&$\infty$&No&No\\
$-1/w$&0.209076&0.1250&$\infty$&No&No\\
$\log(w+0.1)$&0.673380&0.5500&11&Yes&No\\
$-1/(w+0.1)$&0.233522&0.1375&121&Yes&Yes\\\bottomrule
\end{tabular}
\end{center}
The ticket value and the upside supremum follow from
\[
 \pi_{1+X}(X)=\frac1{2u'(1)}\sum_{j=0}^{\infty}u'(1+2^j),\qquad
 \sup_{Y_+}\pi(Y_+)=\sup_{y\ge0}\frac{y\,u'(1+y)}{2u'(1)}.
\]
For the second formula every pointwise bound holds in expectation, and a constant payoff on positive states approaches any supremum. For $u'(w)=(w+c)^{-2}$ the maximum occurs at $y=1+c$ and equals $(1+c)/8$. For $u'(w)=(w+c)^{-1}$ the limit as $y\to\infty$ gives $(1+c)/2$. The largest possible density is $u'(0+)/u'(1)$.

The first row illustrates the difference between one lottery and a class of lotteries. The ordinary St.~Petersburg prize has finite marginal value for square-root utility in the output economy. Replacing it by $Y(n)=4^n$ makes $2^{-n}Y(n)/\sqrt{1+Y(n)}$ tend to one and the sum diverge.

The fourth row separates marginal values from full equilibrium. For shifted log utility take $Y_+(n)=\exp(2^n)$ and $\ell_n=0$. Each positive state contributes at least $1/2$ to expected utility. All three marginal valuations remain finite. Bounded shifted power utility in the last row also bounds utility itself, which removes this obstruction.

\subsection*{Numerical checks}
For all five rows, $u'(w)=(w+c)^{-\gamma}$. The summand including the factor $1/2$ is bounded by $(1+c)^\gamma 2^{-j\gamma}/2$. The file \texttt{Valuation\_Checks.py} encloses the first 120 terms with rational bounds and adds the geometric remainder bound before verifying the printed rounding. It also checks the cash requirements in Table~2.

\newpage
\section{Conclusion}\label{sec:conclusion}
The St.~Petersburg claim has infinite physical expectation. A price of \$20 can nevertheless be consistent with no arbitrage, exceed a particular buyer's reservation price and leave a seller of finite wealth unable to guarantee payment. Each assertion follows from a different valuation criterion.
\subsection*{Collateral and equilibrium prices}
When a prize represents new resources, the extra output can reduce the marginal value of a dollar in precisely the states with the largest payoffs. When a prize transfers resources, someone must be able to deliver it. A cash seller cannot do so for any positive quantity of the uncapped ticket. Collateral changes both the payment and the feasible supply.

Under Theorem~\ref{th:sat}, the amount paid on one ticket tends to the original prize in every fixed state. Yet $p=O(\log C)$ and $t\le W_s/(C-p)$ imply that the number of tickets traded tends to zero. When the gap in expected deliveries diverges, this vanishing position commits nearly all the seller's initial wealth. The shortfall becomes increasingly rare at the same time.

At moderate caps the number of prices can depend on the funding rule and the curvature of preferences. Nonincreasing absolute risk aversion for both agents ensures uniqueness. The example in Section~\ref{sec:count} deliberately departs from that class. Its two extra prices can occur even for a binary ticket. The long tail matters for the large-cap limits, while the price multiplicity already appears in a two-outcome wager.

\subsection*{Marginal valuation and expected utility}
For gains that add to aggregate consumption, bounded $wu'(w)$ controls marginal valuation at high wealth. Bounded $u(w)$ above controls expected utility across all gains. At the other extreme, bounded $u'(w)$ near zero protects the bond and bounded insurance claim against arbitrary consumption losses. The contrast is visible in Table~4. A small shift inside a logarithm changes the insurance verdict without making utility bounded above.

\subsection*{Scope}
The price counts depend on the stated preferences, beliefs and rules for pledging proceeds. The cap is chosen outside the market. The analysis determines prices and quantities conditional on that cap. It leaves open which cap a seller would offer if buyers could choose among several contracts. The two-sided tests instead vary the aggregate endowment and recompute state prices for each economy. They describe when valuation is possible, leaving the financing of a particular insurance contract to a separate market model.

\subsection*{Reproduction}
Both verification scripts require only the standard library in Python 3.9 or later. Run each command in the directory containing the source files.
\begin{flushleft}
\texttt{python3 Valuation\_Checks.py}\\
\texttt{python3 Collateral\_Funding\_Checks.py}
\end{flushleft}
The optional plotting script, \texttt{Collateral\_Price\_Curves.py}, uses NumPy and SciPy to regenerate Figure~\ref{fig:folds}. The drawing commands are embedded in the source. The certified counts do not depend on the plotting grid.
\par\medskip

\par\smallskip\noindent\footnotesize\textbf{Use of AI tools.}
This paper was prepared with AI assistance, using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. The author has reviewed the content and takes full responsibility for it.

\end{document}